\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,textwidth=135mm,textheight=204mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,46,69}
\definecolor{sea}{RGB}{0,101,96}
\definecolor{brick}{RGB}{144,59,34}
\hypersetup{pdftitle={Quadratic moments of compact group orbits and semidefinite lifts},pdfauthor={David Ganz},pdfsubject={Convex algebraic geometry and optimization},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\SSS}{\mathbb S}

\newcommand{\MM}{\mathcal M}
\newcommand{\LL}{\mathcal L}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\UU}{\mathrm U}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\spanR}{span}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Lie}{Lie}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17}{21}\selectfont\bfseries\color{ink}
Quadratic moments of compact group orbits\\[3pt]
and semidefinite lifts\par}
\par\vspace{6pt}{\large David Ganz\par}
\end{center}
\begin{abstract}
Let $X$ be a connected orbit of a compact Lie group acting
linearly. Suppose $X$ has real dimension at least three. The convex hull of its moments through
order $k\ge 2$ has a finite semidefinite lift exactly when $k=2$
and $X$ is an ellipsoid surface in its affine hull. We give a
componentwise version for disconnected orbits.

The main obstruction uses two independent normal Hessians, one
positive definite. For every such pencil we construct a positive
quartic which is not a sum of squares. Its obstruction comes from
an intersection of two quadrics on which an arc persists while a
real point disappears. For a compact connected real analytic
submanifold without boundary of dimension at least three this
rules out quadratic lifts in affine codimension at least two.
Cubic moments never have a finite lift in these dimensions.

For two spheres we show that keeping one row and one column
of the cross moments, together with both marginal moment
matrices, already precludes a finite lift when the dimensions
are positive and sum to at least three. We also classify mixtures
of conjugations for connected compact Lie groups whose connected
center acts by scalars, using the adjoint obstruction of Ganz.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Consider an unknown probability distribution on a unit sphere.
Its possible mean vectors $m$ and second moments $Q$ have the
exact description
\begin{equation}\label{eq:sphereintro}
 \begin{pmatrix}1&m\trans\\m&Q\end{pmatrix}\succeq0,
 \qquad \tr Q=1 .
\end{equation}
For two unit vectors with an arbitrary joint law one can use
this description twice if only the two marginal pairs are needed.
What changes when one asks for the correlations between the
coordinates of the two vectors as well?

Already for a circle and a two-sphere there is no exact description
by a finite system of linear matrix inequalities, even if one may
introduce auxiliary variables and then project them out. Moreover,
the correlations in just one row and one column of the cross
moment matrix suffice for this conclusion. The dimension
condition here concerns the sum of the dimensions of the spheres.

We derive these assertions as part of a more general study of
the first two moment orders beyond linear optimization on a
compact orbit. We first formulate the main results and then
explain the separate roles of local geometry, finite-dimensional
convex duality and the algebra of quartics in the proof.

\subsection{Moments and lift order}

Let $V$ be a finite-dimensional real vector space and
$\varnothing\ne X\subset V$ be compact. Use symmetric tensor
powers over $\R$ and put
\[
 J_k(p)=(1,p,p^{\otimes2},\ldots,p^{\otimes k}),
 \qquad
 M_k(X)=\conv\{J_k(p):p\in X\}.
\]
The convex hull is compact. Its elements are precisely integrals
of $J_k$ against probability measures on $X$. Indeed finite
convex combinations are such integrals, and any integral belongs
to the compact convex hull by separation. A change of affine
coordinates acts by invertible linear substitution on the full
list of moments through a fixed order, including the constant.
We may work in the affine hull of $X$ throughout.

Write $\SSS^r$ for the real symmetric $r$ by $r$ matrices and
$\SSS^r_+$ for their positive semidefinite cone. A set has a
\emph{semidefinite lift of order $r$} if it is the affine image
of an affine slice of $\SSS^r_+$. A set with some such lift is
also called a spectrahedral shadow. A spectrahedron is a set
defined by a linear matrix inequality in the given coordinates,
with affine equations allowed. We use a single real matrix for
measuring order. Several inequalities combine by block diagonal
sum, and a free scalar may be written as a difference of two
nonnegative variables. Complex Hermitian constraints have finite
real versions by passing to real and imaginary parts. We impose
no symmetry on a lift.

\begin{thm}[Compact orbits]\label{th:orbit}
Let $G$ be a compact Lie group acting linearly and continuously
on $V$. Suppose $X=Gp$ is connected of dimension $d\ge 3$. For
each $k\ge2$ the following are equivalent.
\begin{enumerate}
\item $M_k(X)$ admits a finite semidefinite lift.
\item $M_k(X)$ is a spectrahedron.
\item $k=2$ and $X$ is an ellipsoid surface in its affine hull.
\end{enumerate}
In the finite case the least order is $d+2$.
For a possibly disconnected orbit of dimension $d\ge3$, a finite
lift exists exactly when $k=2$ and each connected component is
an ellipsoid surface in its own affine hull.
\end{thm}

An ellipsoid surface means the image of the entire sphere $S^d$
under an affine isomorphism onto its affine span. In the connected
case, after averaging an inner product, it suffices to compare
$d$ with the dimension of the affine hull. A difference of one
gives the sphere, and a larger difference gives nonexistence.
Allowing a disconnected orbit makes the use of the individual
affine spans essential. Two parallel copies of a sphere, for
example, have a larger joint affine span and still admit a lift
for the quadratic body.

\subsection{The geometric assertion}

We say that an affine function $H$ is a \emph{strict supporting
height} at $p\in X$ when $H(p)=0$, $H>0$ elsewhere on $X$,
and its restriction to the smooth manifold near $p$ has
positive definite Hessian at $p$. A \emph{normal Hessian}
is the Hessian on that manifold of an affine function
stationary at $p$. The critical point condition makes this
bilinear form independent of the chart.

\begin{thm}[Manifolds]\label{th:manifold}
Let $X$ be a compact connected real analytic embedded
submanifold without boundary of dimension $d\ge3$ and affine
dimension $m$.
\begin{enumerate}
\item If $m\ge d+2$, the body $M_2(X)$ has no finite
semidefinite lift.
\item For every $m$, the body $M_k(X)$ has no finite
semidefinite lift for $k\ge3$.
\end{enumerate}
In the second assertion a compact $C^2$ embedded manifold
without boundary suffices, with no connectedness assumption.
\end{thm}

At order two this leaves open the case of general analytic
hypersurfaces. The proof also works on smaller pieces. For
example, on every relatively open patch of a nonspherical
orbit in the negative case of Theorem~\ref{th:orbit} there are
point configurations whose quadratic moments require arbitrarily
large lift order. Here and below, spherical shape for an orbit
is understood after a permissible change of coordinates.

The proof of Theorem~\ref{th:manifold} has two stages. First
we show that one definite supporting height and a second
independent normal Hessian give a local obstruction to a lift
of quadratic moments. The required tests are valid on the
entire compact set. Second we prove that a patch on which
all the normal Hessians are proportional in the presence of a
definite one is confined to an affine $(d+1)$-space. Analytic
continuation turns this restriction into the desired
codimension test. At order three we can produce the local
obstruction using just one supporting height.

\subsection{Products and conjugations}

For $r\in S^{a-1}\subset\R^a$ and $s\in S^{b-1}\subset\R^b$
write $\MM_{a,b}(\LL)$ for the convex hull of the data
\begin{equation}\label{eq:jointintro}
 \big(1,r,s,rr\trans,ss\trans,(r\trans C s)_{C\in\mathcal B}\big),
\end{equation}
where $\mathcal B$ is any basis of a linear subspace
$\LL\subset\R^{a\times b}$. Changes of basis preserve the
question. The last coordinates
evaluate a prescribed collection of linear statistics of the
cross moment matrix. The following theorem treats some
substantial omissions from that collection.

\begin{thm}[Partial cross moments]\label{th:cross}
Suppose $a,b\ge2$ and $a+b\ge5$. Each of the following is
sufficient for $\MM_{a,b}(\LL)$ to have no finite semidefinite
lift.
\begin{enumerate}
\item $\LL$ contains all matrix units in one row and one
column, after independent orthogonal changes of coordinates.
\item $\codim\LL<\min(a,b)$.
\item $a=b$ and $\LL$ contains the symmetric matrices.
\end{enumerate}
For $\LL=0$ the body is a spectrahedron.
\end{thm}

The first condition needs only $a+b-1$ scalar observations out
of $ab$. Corollary~\ref{cor:three} sharpens this to three
suitably placed observations in all the indicated dimensions. A projection can turn a set without a lift into one
with a lift, so Theorem~\ref{th:orbit} alone does not prove any
of the three assertions about incomplete data. We give a
criterion on a pair of tangent spaces and construct the
separating polynomials with exactly the required mixed terms.
The same projection argument will have applications to products
of Euclidean balls.

We also consider a different projection. Let $\rho$ be a
unitary representation of a compact connected Lie group $G$
on a nonzero finite-dimensional complex space $V_{\C}$. Given
$k\ge1$, form
\begin{equation}\label{eq:Kdef}
 K_k(\rho)=\conv\big\{
 X\longmapsto \rho(g)^{\otimes k}X(\rho(g)^{\otimes k})^*
 :g\in G\big\}
\end{equation}
on the full complex endomorphism algebra of $V_{\C}^{\otimes k}$.
The ambient space of maps is considered over $\R$. The same
group element acts in every tensor slot.

\begin{thm}[Mixed conjugations]\label{th:channel}
Suppose the connected center acts by scalars. Pull back to
the product of that center and the simply connected cover of
the derived group, omit the common scalar action and discard
inactive simple factors. For $k=1$ the complete list of finite
cases and their least real lift orders is
\[
\begin{array}{lc}
\toprule
\text{Distinct constituents}&\text{Order}\\
\midrule
\text{Trivial alone}&1\\
\text{One standard doublet}&4\\
\text{One standard doublet and the trivial}&5\\
\text{Two doublets on different factors only}&8\\
\bottomrule
\end{array}
\]
A standard doublet is the defining complex representation
of one $\SU(2)$ factor with all other factors acting trivially.
The multiplicities of the listed constituents are arbitrary
positive integers. At $k\ge2$ precisely the scalar case has a
finite lift.
\end{thm}

We use several arguments from the earlier paper on mixed-unitary
channels \cite{Ganz}. Section~\ref{sec:local} adapts its local test.
Section~\ref{sec:rot} recalls the obstruction for the second tensor
power of rotations, and Section~\ref{sec:finite} adapts its finite
tests and approximation argument. In the adjoint reduction we invoke
the one-copy theorem \cite[Theorem~1.2]{Ganz} for groups with a simple
factor of rank at least two. For products of rank-one factors we give
the full argument, including the proof for two copies of the
three-dimensional rotation representation. In particular, the
exception with two independent doublets follows from a
semidefinite description with two trace conditions. One
extra fixed complex line exposes the missing mean coordinates
and destroys finite liftability.

\subsection{The proof in three variables}

Suppose there is a lift of the quadratic body. On a relatively
open part of $X$, nonnegative quadratic polynomials then
have representations as sums of squares in one fixed
finite-dimensional space of smooth functions. We use a
parameter $t$ tending to zero. If a bounded family of these
polynomials $f_t$ satisfies
\[
 t^{-4} f_t(p(tv))\longrightarrow P(v)
\]
in a fixed chart, the Taylor expansion of the functions in
that space forces $P$ to be a sum of squares of polynomials
of degree at most two.

At a point with two independent normal Hessians the available
quadratic polynomials in ambient coordinates produce, in the
limit, quartics of the shape
\begin{equation}\label{eq:pencilintro}
 (|v|^2-1)^2+(q(v)+L(v))^2+\eps Q(v).
\end{equation}
Here $q$ is a quadratic form independent of $|v|^2$, $L$ is
affine, and $Q$ has degree at most two. One must work with
the actual pencil of forms available at the supporting point.
The quartic must belong to the family produced by these
expressions.

The algebraic step, proved in Section~\ref{sec:pencil},
constructs a strictly positive nonsquare-sum quartic of the
form \eqref{eq:pencilintro} for every such pencil, allowing a
change of the second basis vector. The construction starts
in three tangent directions and arranges that the two
quantities being squared have common real zeros. The
restriction of $Q$ to the common zeros is positive yet
cannot be a sum of squares of quadratics there. The proof
uses a one-parameter family of the common zero sets. A real
point disappears, while the values on a persistent arc
continue to bound all the coefficients needed to test a
sum of squares at the missing point. This argument works
also when there are just two distinct eigenvalues.

Sections~\ref{sec:background}--\ref{sec:local} give the
convex and local tools. After the quartic construction,
Sections~\ref{sec:support}--\ref{sec:higher} establish
the geometric obstruction. Section~\ref{sec:orbits}
proves the orbit classification. Sections~\ref{sec:products}
and \ref{sec:sparse} treat products, including the restricted
measurements. Sections~\ref{sec:rot} and \ref{sec:conj} treat
conjugations. Section~\ref{sec:finite} gives finite tests
and consequences for approximation.

\section{Context and distinctions}\label{sec:background}

\subsection{Spectrahedral shadows}

A semidefinite description of $M_k(X)$ would allow all
linear objectives in the given moments to be optimized by
semidefinite programming. These are precisely polynomial
objectives of degree at most $k$ on $X$. For background on
the geometry of lifts see Gouveia, Parrilo and Thomas
\cite{GPT} and Fawzi, Gouveia, Parrilo, Saunderson and
Thomas \cite{Survey}. Duality for these descriptions is
closely related to factorizations with positive semidefinite
matrices \cite{FGPRT}. We give the parts of the argument
needed here, including the handling of affine offsets.
Those offsets matter when measuring the order of a single
matrix.

Scheiderer \cite{Sch} disproved the general assertion that
every convex semialgebraic set has a semidefinite lift. One
part of the method tests nonnegativity by pulling functions
back to spheres of infinitesimal scale in smooth coordinates.
Fawzi \cite{Faw} used local sums of squares to rule out lifts
of sets of separable states. Our local lemma belongs to this
line of work. We give its real-variable proof to specify the
boundedness needed for a family of inequalities which
depends on the scale. No lifting map is assumed differentiable
before the use of semialgebraic selection.

There are several measures of size in semidefinite
representation theory. A lower bound on the number of rows
of a single matrix can be weaker than an obstruction to even
arbitrarily many smaller blocks. See Averkov \cite{Av} on
the optimal size of blocks for polynomial optimization and
Saunderson \cite{Sau} on restrictions arising from chains of
faces. The negative cases here exclude every finite assembly
of blocks. Our numerical orders in the positive cases refer
only to their total size in a single real matrix.

\subsection{Polynomials on algebraic sets}

For a projective variety, the question whether each
nonnegative quadratic form is a sum of squares of linear
forms has a geometric answer under the hypotheses of the
minimal degree theorem of Blekherman, Smith and Velasco
\cite{BSV}. A general semidefinite lift allows much more
freedom. The functions being squared can initially lie in an
arbitrary finite-dimensional space of functions. The bounded-degree
restriction in our contradiction arises only after rescaling
and taking a limit.

The distinction also occurs in the construction of the
quartic. On an auxiliary intersection of two quadrics we
test whether a specified positive polynomial can equal a sum
of squares with a specified degree bound. We do not rule out
a representation by squares of higher degrees on that
intersection. Indeed the relevant auxiliary real sets have
dimension one, in a regime in which Scheiderer's theorem
on convex hulls of semialgebraic curves \cite{Curve} gives
finite lifts. Further results on the size of representations
of curves appear in \cite{AS,Curves}. The failure of a
specific degree bound on a curve serves here to exclude
every lift of a different body, defined on a manifold of
dimension at least three.

The role of three tangent directions is consistent with the
low-dimensional sum-of-squares phenomena of Hilbert
\cite{Hilbert}. Homogenizing a quartic in two variables
gives a ternary quartic, hence a sum of squares if
nonnegative. Homogenizing a quartic in three variables
creates room for the classical examples in four variables,
including those of Choi and Lam \cite{CL}. We use a direct
coefficient argument for a related form in
Section~\ref{sec:higher}. The two-variable observation
explains a limitation of the particular local test, without
deciding the lift problem for general surfaces.

\subsection{First moments and orbitopes}

The convex hull of a compact group orbit is an orbitope
\cite{SSS}. A full list of moments of a single orbit is
itself an orbit under a direct sum of symmetric powers,
so its convex hull is again an orbitope. The representation
in which the orbit sits is crucial. For instance, the
defining matrices of the rotation group have spectrahedral
convex hulls \cite{SPW}. Including all quadratic functions
of those matrices gives a very different conclusion below.

The theory of polar representations provides a large
positive class of examples at the level of linear
coordinates. We refer to Biliotti, Ghigi and Heinzner
\cite{BGH} for the geometry of polar orbitopes and to
Kobert and Scheiderer \cite{KS} for spectrahedral
descriptions. Our classification starts at degree two and
uses no hypothesis on a section of the representation or
on the multiplicities of its constituents. The local
obstructions concern all lifts, including lifts which break
the symmetry of the orbit. For equivariant lifts and the
associated restrictions on sums of squares see Fawzi,
Saunderson and Parrilo \cite{FSP}.

Another source of nonrepresentability for highly symmetric
cones comes from curvature operators with nonnegative
sectional curvature \cite{BKM}. Our use of curvature is
different. We compute the second derivatives of affine
heights on the embedded set of points whose moments are
taken. Their linear span determines which quartics can
occur in the local test. We do not impose conditions on an
intrinsic Riemann curvature operator.

\subsection{Keeping or forgetting coordinates}

Mixed-unitary rank counts the number of unitary
conjugations in a decomposition of an individual channel
\cite{Girard}. The lift order studied in
Theorem~\ref{th:channel} instead concerns a simultaneous
description of the entire convex set. Similarly the
complexity of deciding membership in growing dimensions
\cite{LW} does not by itself imply a failure of
representability in fixed dimension.

In the matrix of a conjugation the entries are quadratic
expressions in the real and imaginary parts of the entries
of the unitary. A convex hull of such conjugations is
therefore a projection of a quadratic moment body. Which
coordinates survive the projection is a mathematical issue.
The two independent quaternion parameters occurring in
Theorem~\ref{th:channel} will give all homogeneous quadratic
moments, while the linear ones can be lost. This explains
the need to analyze \eqref{eq:Kdef} separately, beyond an
application of the compact orbit classification.

\section{From a lift to a local test}\label{sec:local}

We adapt the local test of \cite[Section~3]{Ganz} to the polynomial
coordinates used here.

We work first with a general finite list of polynomial
coordinates. Let $X\subset\R^m$ be nonempty and compact,
and let $J:X\to\R^N$ have polynomial entries, the first of
which is the constant one. Write
\[
 V_J=\spanR\{J_1,\ldots,J_N\}\subset C(X),\qquad
 K=\conv J(X).
\]
A member of $V_J$ is nonnegative on $X$ precisely when the
corresponding linear objective is nonnegative on $K$.

\subsection{Reduction to a strictly feasible slice}

\begin{lem}\label{lem:dual}
Suppose $K$ has a lift of order $r$. It has one of order
at most $r$ of the form
\[
 S=\{Z\succeq0:\mathcal A Z=b\},\qquad K=T(S),
\]
where $\mathcal A$ is linear, $T$ is affine and $S$
contains a positive definite matrix. For any affine $f$
on the output space with $f\ge0$ on $K$ there are $D\succeq0$
and $c\ge0$ such that
\begin{equation}\label{eq:slack}
 f(T(Z))=c+\ip{D}{Z}\qquad(Z\in S).
\end{equation}
The matrix pairing is the trace pairing. One can take
$c=\min_K f$.
\end{lem}

\begin{proof}
Choose a feasible matrix $Z_0$ of maximum rank in the
given lift. For any other feasible matrix $Z$,
\[
 \ker\big((Z_0+Z)/2\big)=\ker Z_0\cap\ker Z,
\]
because a nonnegative quadratic form vanishes just on
its kernel. Maximality gives $\ker Z_0\subseteq\ker Z$.
Compression to the image of $Z_0$ loses no feasible
matrices. Restrict the original affine map and equations
to that space. If the image has dimension zero the
output is a point and we use the scalar slice $[1]$.

Write $f(T(Z))=\alpha+\ip{H}{Z}$. The infimum over $S$
is finite, since the image is compact. Slater duality
for semidefinite programming \cite[Section 5.2]{BV}
gives a vector $y$ such that
\[
 D=H-\mathcal A^* y\succeq0,\qquad
 \min_K f=\alpha+\ip{b}{y}.
\]
The strictly feasible side is the primal and the optimum
just invoked is attained on the dual side. Substitution
on $S$ gives \eqref{eq:slack}.
\end{proof}

\begin{prop}[Cone duality]\label{prop:duality}
Finite semidefinite liftability is equivalent among the sets
\[
 K,\qquad \cone K,\qquad
 \{a\in\R^N:\ip{a}{J(p)}\ge0\ \text{for all }p\in X\}.
\]
The last set can equivalently be replaced by the cone of
nonnegative functions in $V_J$.
\end{prop}

\begin{proof}
The last cone of coefficient vectors is the dual of
$\cone K$. The cone over $K$ is closed since a convergent
sequence $\lambda_i z_i$, $\lambda_i\ge0$, $z_i\in K$,
has bounded first coordinates $\lambda_i$ and $K$ is
compact. It is recovered by taking the dual again.

A finite lift of a nonempty set gives a finite lift of
the cone of all coefficient vectors of linear functionals
nonnegative on it. Indeed compress as in
Lemma~\ref{lem:dual}. The dual equations there, with
$\alpha$ and $H$ now linear in the coefficients, give a
description using $y$, a nonnegative scalar and a
positive semidefinite matrix. For this implication
compactness is unnecessary. Every nonnegative linear
functional has finite infimum on the nonempty set, so
duality applies and one uses the infimum in place of the
minimum. Conversely the displayed certificate implies
nonnegativity whether or not the infimum is attained
on the primal side.

Apply this implication to $K$ to obtain the last cone
in the statement, then to that cone to recover $\cone K$.
The slice at first coordinate one recovers $K$.
Finally the map from coefficient vectors to $V_J$ is
a surjection. The nonnegative function cone is the
image of the last cone, which in turn is its full
linear preimage. Both operations preserve existence of
a finite lift.
\end{proof}

In particular, if the moment body has no lift, neither
does the cone of ambient polynomials of the indicated
degree nonnegative on $X$, even before quotienting out
the equations of $X$.

\subsection{Selecting functions on a smooth patch}

We record why semialgebraicity of the original set
can often be deduced directly.

\begin{lem}\label{lem:recover}
Suppose $V_J$ contains the restrictions of the coordinates
of $p$ and of $|p|^2$, with these linear expressions in
$J$ valid on the ambient space. Then
\[
 X=\{p\in\R^m:J(p)\in K\}.
\]
In particular a lift implies that $X$ is semialgebraic.
\end{lem}

\begin{proof}
If $J(p)=\sum_i\lambda_i J(p_i)$ is a convex combination
with $p_i\in X$, the indicated coordinates give
\[
 \sum_i\lambda_i|p_i-p|^2
 =\sum_i\lambda_i|p_i|^2-2\ip{p}{\sum_i\lambda_i p_i}
   +|p|^2=0 .
\]
Every $p_i$ of positive weight therefore equals $p$.
The other inclusion follows from the definition of $K$.
A lift expresses $K$ by existential real algebraic
conditions using principal minors. Real quantifier
elimination \cite{BCR} gives semialgebraicity of $K$
and of the displayed preimage.
\end{proof}

\begin{lem}[One space of functions]\label{lem:space}
Let $X$ be semialgebraic and suppose $K$ admits a finite
lift. There is a finite-dimensional space $\mathcal W$
of real functions on $X$ for which every nonnegative
member of $V_J$ is a sum of squares of members of
$\mathcal W$. On any relatively open smooth part of $X$
of class $C^2$, these functions are simultaneously $C^2$
on a dense relatively open subset.
\end{lem}

\begin{proof}
Use the strictly feasible lift of Lemma~\ref{lem:dual}.
For each $p\in X$ minimize $\tr(Z^2)$ over
\[
 Z\in S,\qquad T(Z)=J(p).
\]
This feasible set is nonempty, closed and convex. The
objective is coercive and strictly convex on symmetric
matrices, so the minimum exists and is unique. Call the
minimizer $Z(p)$. Its graph is defined by feasibility
and comparison with every other feasible matrix. The
entries of $Z(p)$ are thus semialgebraic. The unique
positive semidefinite square root $B(p)$ is specified
by $B(p)^2=Z(p)$ and $B(p)\succeq0$, hence also has
semialgebraic entries.

Take the span of the entries of $B$ and the constant
one. If $f(J(p))\ge0$ on $X$, the certificate
\eqref{eq:slack} gives
\[
 f(J(p))=(\sqrt c)^2+\|D^{1/2}B(p)\|_F^2 ,
\]
where $\|\cdot\|_F$ is Frobenius norm. This is the
required identity with a single space independent of $f$.

For regularity one may work on a ball where $X$ is an
embedded $C^2$ manifold. Use a finite semialgebraic
stratification on that ball on which all entries are
smooth \cite{BCR}. The union of the closures of
lower-dimensional strata has empty relative interior.
Full-dimensional strata are open locally on the
manifold by the inverse function theorem. The resulting
open patches are dense. Taking the union of neighborhoods
of regularity over such balls proves the assertion.
\end{proof}

This construction avoids a global continuity assertion
about preimages on the boundary of a spectrahedral
shadow. All functions are defined at every point, but
the Taylor calculation uses a fixed smooth patch. It is
therefore important below to have an open set of
geometrically usable points, rather than a single
prescribed point which might be exceptional.

\subsection{A bounded Gram matrix}

Let $\phi=(\phi_1,\ldots,\phi_n)\trans$ be a basis
column of $\mathcal W$, with independence as functions
on $X$. If $F_t\in V_J$ are nonnegative and uniformly
bounded on $X$, then
\begin{equation}\label{eq:Gram}
 F_t=\phi\trans G_t\phi,\qquad G_t\succeq0,
 \qquad \sup_t\|G_t\|<\infty
\end{equation}
for any choices of positive semidefinite Gram matrices
in this basis. Existence follows by adding the outer
products of coefficient vectors in Lemma~\ref{lem:space}.
To check the bound, choose $p_1,\ldots,p_n$ so that the
vectors $\phi(p_i)$ span $\R^n$. A failure to span even
when all of $X$ is allowed would be a nontrivial linear
relation among the basis functions. The fixed matrix
$E=\sum_i\phi(p_i)\phi(p_i)\trans$ is positive definite.
Consequently
\[
 \lambda_{\min}(E)\tr G_t
 \le\ip{G_t}{E}=\sum_iF_t(p_i).
\]
This controls the trace and hence every eigenvalue. The
evaluation points may lie outside the smooth patch.

\begin{lem}[Local rescaling]\label{lem:scale}
Under the assumptions of Lemma~\ref{lem:space}, choose
a $C^2$ chart $p(u)$ at a point of simultaneous
regularity, with $u\in\R^d$ centered at zero. Suppose
the nonnegative $F_t\in V_J$ are uniformly bounded on
$X$ as $t\downarrow0$, and
\begin{equation}\label{eq:limit}
 \frac{F_t(p(tv))}{t^4}\longrightarrow P(v)
\end{equation}
uniformly for $|v|\le1$, where $P$ is a polynomial.
Then $P$ is a sum of squares of polynomials of degree
at most two on $\R^d$.
\end{lem}

\begin{proof}
Put $A_t=G_t^{1/2}$. By \eqref{eq:Gram} the operator
norms of these square roots are bounded. Taylor expansion
with a uniform little-oh remainder on the shrinking
ball gives
\[
 \phi(p(tv))=a+tBv+t^2C(v,v)+o(t^2),
\]
where $C$ is a vector-valued bilinear map. Thus
\begin{align*}
 t^{-2}A_t\phi(p(tv))&=R_t(v)+o(1),\\
 R_t(v)&=t^{-2}A_ta+t^{-1}A_t Bv+A_t C(v,v).
\end{align*}
The squared norm on the left in the first line is the
left side of \eqref{eq:limit}. In particular the
polynomials $R_t$ are uniformly bounded on the unit ball.
The supremum norm there is a norm on this fixed
finite-dimensional vector polynomial space. It bounds
the coefficients, even though the first two terms in
the formula for $R_t$ carry negative powers of $t$.
Take a sequence tending to zero along which all those
coefficients converge. Its limit $R$ satisfies
$P(v)=|R(v)|^2$ on the ball. The two polynomials agree
on all of $\R^d$ by the polynomial identity theorem.
\end{proof}

We shall use twice the following elementary companion.
For a fixed number of variables and a fixed degree
bound $e$, the cone of sums of squares of polynomials
of degree at most $e$ is closed in coefficient space.
Indeed use the monomial column in place of $\phi$
and finitely many points in the unit ball in
\eqref{eq:Gram}. Convergence of coefficients bounds
the evaluations. A subsequential limit of the Gram
matrices is positive semidefinite and represents the
limit polynomial. Moreover any polynomial of degree at
most $2e$ which is a sum of polynomial squares admits
only summands of degree at most $e$, after zero
summands are removed. The top-degree homogeneous parts
of highest degree cannot have squares summing to zero
unless each vanishes.

\begin{rem}\label{rem:local}
For a local contradiction one can also start with a
compact semialgebraic neighborhood $Y$ contained in a
chart and with a compact lifted set containing $J(Y)$
on which the chosen inequalities remain valid. Choose
preimages only for $Y$ and take a basis on $Y$.
The proof uses the valid inequalities on the lifted
set and the regularity of their representations just
on $Y$. Equality between the lifted set and
$\conv J(Y)$ is unnecessary in this version.
\end{rem}

\section{A quartic from every definite pencil}\label{sec:pencil}

The obstruction needed at order two is a particular
algebraic fact about quadratic polynomials. In this section
every occurrence of degree refers to degree in the
ambient real variables before restriction to a zero set.

\begin{thm}\label{th:pencil}
Let $D$ be a positive definite quadratic form in $d\ge3$
variables, and let $q_1$ be a real quadratic form outside
$\R D$. There are a form $q$ with
$\spanR(D,q)=\spanR(D,q_1)$, an affine function $L$ and a
polynomial $Q$ of degree at most two with the following
properties. Set $A=D-1$ and $B=q+L$.
\begin{enumerate}
\item $Q>0$ on $\{A=B=0\}$, a nonempty compact set.
\item On that set $Q$ is not a sum of restrictions of
squares of polynomials of degree at most two.
\item For every positive definite real symmetric two by
two matrix $W$ and all sufficiently small $\eps>0$,
\begin{equation}\label{eq:posquartic}
 P=(A,B)W(A,B)\trans+\eps Q
\end{equation}
is strictly positive everywhere and is not a sum of
polynomial squares.
\end{enumerate}
The choice of how small $\eps$ must be may depend on $W$.
In the second assertion two can be replaced by any prescribed
finite degree bound, by allowing $L,Q$ to depend on that bound.
\end{thm}

The freedom in the matrix $W$ will matter when we restrict
the observed cross moments. It permits a change of basis in
the two equations even after the auxiliary zero set has been
constructed.

\subsection{Reduction to two types of spectra}

Use an invertible linear change to make $D=|v|^2$. In an
orthonormal eigenbasis for $q_1$ take three eigendirections
including two different eigenvalues. Restrict for the moment
to their span. When the three eigenvalues are not distinct,
we can multiply $q_1$ by $-1$ to make the repeated one
the larger. Write the resulting eigenvalues as
$\lambda_-<\lambda_0\le\lambda_+$. Subtract $\lambda_0 D$
and divide by $\lambda_0-\lambda_-$. Assign the middle
direction to $x$, the top to $y$, and the bottom to $z$.
On the chosen three-space,
\[
 D=x^2+y^2+z^2,\qquad
 q=\beta y^2-z^2,\qquad
 \beta=\frac{\lambda_+-\lambda_0}{\lambda_0-\lambda_-}\ge0 .
\]
These operations define $q$ on the entire space.
They do not change the pencil. In both cases put
\[
 Q_0=\tfrac12-z .
\]
We construct $B=q+L$ so that $Q_0$ is positive on the
common zeros in three variables. Fix an integer $e\ge2$,
the degree allowed for the polynomials being squared.

\subsection{Interpolation with a vanishing weight}

The following observation will be used with weights that
are squares of coordinates along an arc. The weights
can become negative at points outside that arc.

\begin{lem}\label{lem:interpolate}
Let $I$ be a nondegenerate compact interval, $z_*$ a
fixed real number, and $Q_0$ a polynomial nonnegative on
$I$ with $Q_0(z_*)<0$. Let $W_{j,t}$, $1\le j\le h$,
be polynomials uniformly bounded below by a positive
constant on $I$ with $W_{j,t}(z_*)\to0$ as $t\to0^+$.
Fix $D_0\ge0$. For all sufficiently small $t>0$ there
is no equality on $I$ of the form
\begin{equation}\label{eq:interp}
 Q_0=\sum_\ell a_\ell^2+
 \sum_{j=1}^h W_{j,t}\sum_\ell b_{j,\ell}^2
\end{equation}
with real polynomials of degrees at most $D_0$.
The numbers of summands may vary with $t$.
\end{lem}

\begin{proof}
An equality on $I$ is a polynomial identity. Fix distinct
nodes $s_0,\ldots,s_{D_0}$ in $I$ and let $l_i$ be the
real coefficients for evaluation at $z_*$ by Lagrange
interpolation at those nodes. With $M=\max_I Q_0$ and
$\gamma>0$ a common lower bound for the weights,
\[
 \left(\sum_\ell b_{j,\ell}(s_i)^2\right)^{1/2}
 \le (M/\gamma)^{1/2}.
\]
The triangle inequality applied to the entire vector of
evaluations at $z_*$ gives
\[
 \sum_\ell b_{j,\ell}(z_*)^2
 \le \frac{M}{\gamma}\left(\sum_i |l_i|\right)^2=:C_0 .
\]
Consequently \eqref{eq:interp} at $z_*$ would imply
$Q_0(z_*)\ge -C_0\sum_j |W_{j,t}(z_*)|$. The right side
tends to zero. This is impossible for small $t$.
\end{proof}

The independence of $C_0$ from the number of summands
will let us treat arbitrary sum-of-squares representations
on the auxiliary curve directly.

\subsection{Three distinct eigenvalues}

Suppose $\beta>0$. Take
\begin{equation}\label{eq:Bdistinct}
 B=\beta y^2-z^2+z+\delta,\qquad \delta>0 .
\end{equation}
On $A=B=0$ the equations become
\begin{align}
 y^2&=Y_\delta(z)=(z^2-z-\delta)/\beta,\nonumber\\
 x^2&=X_\delta(z)=1-z^2-Y_\delta(z).
 \label{eq:XY}
\end{align}
Since $|z|\le1$, the first line excludes $z\ge0$.
It follows that $Q_0>0$ there. There is also a
nondegenerate compact interval $I\subset(-1,0)$ on which
both $X_\delta$ and $Y_\delta$ are uniformly positive
for small $\delta$. At $\delta=0$, one has
$X_0(0)=1$ and $Y_0$ positive at every sufficiently
small negative $z$. Choose the interval strictly inside
the common positive region and use continuity.

Suppose that $Q_0$ were a sum of squares on the
intersection, with each summand before squaring of
degree at most $e$. On the intersection we may reduce
one such polynomial to
\[
 a(z)+x b(z)+y c(z)+xy f(z).
\]
Indeed replace each even power of $x$ or $y$ by the
appropriate power of \eqref{eq:XY}, leaving at most one
factor of each. The four univariate coefficients have
degree bounds $e,e-1,e-1,e-2$ respectively. No
denominators depending on $z$ occur. We do not need an
ideal-theoretic assertion about the full real zero set.

For each $z\in I$ all four choices of signs of $x,y$
give points of the intersection. Averaging the square
over the signs eliminates the cross terms. Summing over
all the putative squares gives
\[
 Q_0(z)=\sum_\ell
 \left(a_\ell^2+X_\delta b_\ell^2+Y_\delta c_\ell^2
                 +X_\delta Y_\delta f_\ell^2\right)(z).
\]
At $z_*=1$, we have $X_\delta(1)=\delta/\beta$ and
$Y_\delta(1)=-\delta/\beta$, while $Q_0(1)=-1/2$.
Lemma~\ref{lem:interpolate} excludes this representation
for all sufficiently small $\delta>0$. At $\delta=0$
the point $(0,0,1)$ itself belongs to the intersection,
isolated from the arc with negative $z$. For positive
$\delta$ there are no real solutions at height one.
The polynomial identity forced by the arc still tests
the equality there.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=3.45cm,y=2.4cm,font=\small]
\fill[sea!10] (-.47,-.055) rectangle (-.22,1.04);
\draw[->,ink] (-.82,0)--(1.16,0) node[right] {$z$};
\draw[->,ink] (0,-.42)--(0,1.22);
\draw[sea,very thick,domain=-.69:1.1,samples=90] plot (\x,{1-2*\x*\x+\x+.06});
\draw[brick,very thick,domain=-.69:1.1,samples=90] plot (\x,{\x*\x-\x-.06});
\draw[ink,dashed] (1,-.32)--(1,.68);
\fill[sea] (1,.06) circle(1.7pt);
\fill[brick] (1,-.06) circle(1.7pt);
\node[sea,above] at (.5,1.06) {$X_\delta$};
\node[brick,below] at (.44,-.31) {$Y_\delta$};
\node[ink,above] at (1,.68) {$z_*$};
\node[sea,below] at (-.345,-.055) {$I$};
\end{tikzpicture}
\caption{The two weights in \eqref{eq:XY} for
$\beta=1$, $\delta=0.06$. On the shaded interval both
are positive. Their values at $z_*=1$ approach zero
from opposite sides as $\delta$ decreases. The drawing
illustrates the interpolation step, independently of the
degree-dependent choice of $\delta$ in the proof.}
\label{fig:weights}
\end{figure}

\subsection{A repeated eigenvalue}

Now $\beta=0$. A polynomial depending only on $z$
would usually prescribe a finite set of $z$-values,
so we introduce a transverse linear term. Fix $h=1/8$
and let
\begin{align}
 B&=-z^2+z+hx+\delta,\nonumber\\
 D_*(z)&=h\sqrt{1-z^2}-z+z^2,\qquad \tfrac12\le z\le1,
 \nonumber\\
 \delta_*&=\max_{1/2\le z\le1}D_*(z).
 \label{eq:Brep}
\end{align}
The maximum is strictly positive. In fact, putting
$z=1-\tau$ gives
\[
 D_*(1-\tau)=h\sqrt{2\tau-\tau^2}-\tau+\tau^2>0
\]
for sufficiently small $\tau>0$. The values at $1/2$
and $1$ are negative and zero respectively. Also
$D_*(z)\le h\sqrt{3}/2<h$ on the indicated interval.
Fix any maximizing $z_*\in(1/2,1)$.

For a real point on $A=B=0$ in this interval the
sphere equation implies $x\ge-\sqrt{1-z^2}$ and hence
$\delta=z^2-z-hx\le D_*(z)$. Thus for $\delta>\delta_*$
all real points of the intersection have $z<1/2$.
The polynomial $Q_0$ is again strictly positive there.

On the common zeros substitute
\begin{equation}\label{eq:repsub}
 x=X(z)=(z^2-z-\delta)/h,\qquad
 y^2=Y(z)=1-z^2-X(z)^2 .
\end{equation}
At $\delta=\delta_*$ we have $Y(0)=1-(\delta_*/h)^2>0$.
Thus $Y$ is bounded away from zero on a fixed
nondegenerate interval $I$ about zero for $\delta$ just
above $\delta_*$. At the maximizing $z_*$,
$X(z_*)\to-\sqrt{1-z_*^2}$ and $Y(z_*)\to0$.

A polynomial of degree at most $e$ reduces by
\eqref{eq:repsub} to $a(z)+yb(z)$ with $\deg a\le2e$
and $\deg b\le2e-2$. For instance a monomial
$x^i y^{2j+1}z^\ell$ contributes a coefficient of $y$
of degree at most $2i+4j+\ell$, bounded by $2e-2$.
Average the squares over both signs of $y$ for $z\in I$.
The resulting identity would be
\[
 Q_0(z)=\sum_\ell a_\ell(z)^2+Y(z)\sum_\ell b_\ell(z)^2.
\]
This contradicts Lemma~\ref{lem:interpolate} with
$t=\delta-\delta_*$ and $D_0=2e$. At $z_*$ the left
side is strictly negative. The proof needs no
nondegeneracy assumption about the maximum defining
$\delta_*$.

\subsection{Extension in the other tangent directions}

Write $v=(x,y,z,w)$, where $w$ comprises the remaining
$d-3$ coordinates, and extend $L$ using the same affine
formula independent of $w$. Use the full forms $D,q$.
The set
\[
 Z=\{D=1,\ q+L=0\}
\]
is compact and nonempty by the arc in the three-space.
On $Z\cap\{w=0\}$ we have $Q_0>0$. Hence for some
$C>0$ the quadratic
\begin{equation}\label{eq:Qextend}
 Q(v)=Q_0(z)+C|w|^2
\end{equation}
is strictly positive on all of $Z$. Indeed, on the
compact subset where $Q_0\le0$, if it is nonempty,
$|w|$ has a positive minimum. On restriction to $w=0$,
a sum of squares for $Q$ on $Z$ would give one for
$Q_0$ with no increase in degrees. This proves the first
two assertions of Theorem~\ref{th:pencil}.

For the third, put $\lambda=\lambda_{\min}(W)>0$.
For $0<\eps\le1$ the right side of \eqref{eq:posquartic}
is bounded below by
\[
 \lambda (D(v)-1)^2-C'(1+|v|^2).
\]
It is therefore strictly positive outside a ball
independent of $\eps$ in this range. Inside the ball $Q$
is positive on an open neighborhood of $Z$. On its
compact complement the first term of
\eqref{eq:posquartic} has a positive minimum if the
complement is nonempty. Decreasing $\eps$ gives strict
positivity everywhere.

Finally, any representation as a sum of squares could
use only polynomials of degree at most two. Restricting
to $Z$ and dividing every summand before squaring by
$\sqrt{\eps}$ gives a forbidden representation of $Q$.
This completes the proof of Theorem~\ref{th:pencil}.

\begin{rem}\label{rem:weights}
The conclusion is invariant under affine changes of
the tangent variables. Also, if the pair $(A,B)$
is replaced by any invertible linear recombination,
the common zero set does not change. A positively
weighted sum of the new squared equations is a
positive definite quadratic expression in the old
equations. These two freedoms will let us remove all
unwanted products of pairs of tangent coordinates in
Section~\ref{sec:sparse}.
\end{rem}

\section{Supporting heights and normal Hessians}\label{sec:support}

In this section a smooth part of $X$ means a relatively
open subset on which $X$ is locally an embedded manifold
without boundary of the indicated regularity. The
supporting inequalities concern all of $X$. We use
Euclidean coordinates on an affine hull. The conclusions
are invariant under invertible affine transformations.

\subsection{A patch of strict supports}

\begin{lem}\label{lem:support}
Let $X\subset\R^m$ be a compact $C^2$ embedded manifold
without boundary, of positive dimension. Some nonempty
relatively open subset consists of points admitting
strict supporting heights. Moreover if $p$ is such a
point and $H$ such a height, then
\begin{equation}\label{eq:dist}
 |x-p|^2\le C H(x)\qquad(x\in X)
\end{equation}
for a constant $C$.
\end{lem}

\begin{proof}
Choose a center $c\in\R^m$ and a point $p$ maximizing
$|x-c|$. The affine function $H(x)=\ip{p-c}{p-x}$
satisfies
\[
 2H(x)=|p-c|^2-|x-c|^2+|x-p|^2\ge |x-p|^2 .
\]
This height vanishes only at $p$. In a chart at $p$
the lower bound has positive definite Hessian because
the chart derivative is injective. The height therefore
has positive definite Hessian there and $p-c$ is
normal to the tangent space.

For $y$ near $p$ put $n_y=\operatorname{proj}_{N_y X}(p-c)$,
where $N_yX$ is the normal space. Then $n_y\to p-c$
and $H_y(x)=\ip{n_y}{y-x}$ has zero tangent derivative
at $y$. Choose a small convex coordinate ball about the
origin of the chart at $p$ on which the Hessian of
$H$ in chart coordinates dominates a fixed positive
multiple of the identity, including on its closure.
This remains true, with half the bound, for $H_y$
and all $y$ sufficiently close to $p$. In this ball,
with $y$ in its interior, strict convexity gives a
unique minimum of value zero at $y$. On the compact
complement in $X$ of the open chart ball, $H$ has
strictly positive minimum and $H_y\to H$ uniformly.
This gives the desired open subset.

For an arbitrary strict supporting height, the Taylor
expansion in a chart bounds $H$ below locally by a
positive multiple of the squared coordinate norm.
The chart is locally Lipschitz. On the compact
complement of the chosen neighborhood the positive
minimum of $H$ gives \eqref{eq:dist}.
\end{proof}

The estimate \eqref{eq:dist} and the persistence
argument only require that $X$ be compact and $C^2$
near the particular supporting point. The farthest
point construction uses smoothness at an actual
maximizer.

\subsection{Collapse of a one-dimensional normal image}

Let $p=p(u)$ parametrize a chart in $X$. Put
$p_i=\partial_i p$, $p_{ij}=\partial_i\partial_j p$.
Projection to the orthogonal complement of the tangent
space will be denoted by $\pi_N$. The dimension of the
space of normal Hessians equals
\begin{equation}\label{eq:firstnormal}
 \dim\spanR\{\pi_N p_{ij}:1\le i,j\le d\}.
\end{equation}
In fact a normal vector $n$ gives the matrix of entries
$\ip{n}{\pi_N p_{ij}}$. Taking the transpose of this
linear map gives the stated rank. Its image dimension
is independent of the coordinate chart. Changes of
chart add only tangent terms to the transformation
law for second derivatives, in addition to the
invertible change on pairs of indices.

\begin{lem}\label{lem:collapse}
Let $p(u)$ parametrize a $C^3$ embedded manifold of
dimension $d\ge2$ on a coordinate ball. Suppose that
at each point some normal Hessian is definite, and that
\eqref{eq:firstnormal} equals one throughout the ball.
Then near every point the parametrized manifold is
contained in an affine space of dimension $d+1$.
\end{lem}

\begin{proof}
The normal part $\pi_N p_{11}$ is nonzero everywhere
by definiteness. Use its normalization as the unit
normal $\nu$ spanning the line of \eqref{eq:firstnormal}.
It is $C^1$. Write
\begin{equation}\label{eq:frame}
 p_{ij}=\sum_a\Gamma_{ij}^a p_a+b_{ij}\nu.
\end{equation}
The coefficients are $C^1$ by independence of the
frame, and the symmetric matrix $b$ is nonsingular.
Indeed its scalar multiples give every normal Hessian.

Consider the varying space $E$ spanned by the $d$
first derivatives and $\nu$, and put
$w_k=\operatorname{proj}_{E^\perp}\partial_k\nu$.
Differentiating \eqref{eq:frame} and projecting
at the given point, every term except $b_{ij}w_k$
vanishes. For terms involving derivatives of $p_a$
this uses \eqref{eq:frame} itself. Commuting the
third derivatives in $i,k$ gives
\[
 b_{ij}w_k=b_{kj}w_i.
\]
Let $b^{ij}$ be the entries of the inverse matrix.
Multiplication by $b^{ij}$ and summation in $i,j$
give $d w_k=w_k$. Hence $w_k=0$ for all $k$.

All derivatives of the columns of the matrix
$F=(p_1,\ldots,p_d,\nu)$ now lie in the span of
the columns. Along a line segment inside the ball
we obtain $F'=F A$ for a continuous matrix $A$.
If $\ell$ is a constant row annihilating the initial
span, then $\ell F$ solves this equation with zero
initial data and vanishes throughout. Thus $E$
is constant. Integrating the derivatives of $p$
places the image in a translate of this fixed
$(d+1)$-space.
\end{proof}

\begin{cor}\label{cor:two}
Under the hypotheses of Theorem~\ref{th:manifold},
if $m\ge d+2$, some nonempty relatively open subset
of $X$ has both a strict supporting height at every
point and at least two independent normal Hessians
there. The same conclusion holds inside any prescribed
nonempty relatively open patch on which each point
admits a strict supporting height.
\end{cor}

\begin{proof}
Start on a patch from Lemma~\ref{lem:support} or
on the prescribed patch. If the rank in
\eqref{eq:firstnormal} never reaches two, it is
identically one there by definiteness. Apply
Lemma~\ref{lem:collapse}. Each affine equation for
the resulting $(d+1)$-space holds on an open subset
of the connected real analytic manifold. The real
analytic identity theorem therefore extends the
equation to the whole manifold. This contradicts
its affine dimension. At any point where the rank
is at least two it remains at least two in an open
neighborhood by continuity of a nonzero minor.
\end{proof}

\subsection{A useful feature of sets on spheres}

Suppose a compact set $X$ lies on a Euclidean sphere
of radius $R>0$ centered at the origin, and $p$ is a
point of a smooth patch. A strict supporting height
at each such point is given by
\begin{equation}\label{eq:radial}
 H_p(x)=R^2-\ip{p}{x}=\tfrac12|p-x|^2\qquad(x\in X).
\end{equation}
The left expression is affine on the ambient space.
Its quadratic part in tangent coordinates is positive
definite. Formula \eqref{eq:radial} remains valid
even if $X$ consists of many components. In particular,
a choice of support for one component does not
introduce a new zero on another component.

When the tangent computations are made in the affine
hull of a single component, an affine function there
extends to the entire ambient space. One can use the
global support \eqref{eq:radial} as the first function
and extend just the second one arbitrarily. This
observation avoids assuming that the quadratic body
of a component is a face of that of the union.

\section{The quadratic obstruction}\label{sec:quadratic}

\subsection{A local criterion on a compact set}

\begin{thm}\label{th:local2}
Let $X\subset\R^m$ be compact, with a nonempty
relatively open $C^2$ manifold patch of dimension
$d\ge3$. Suppose every point of this patch admits
a strict supporting height on $X$, and at each point
there are two independent normal Hessians. Then
$M_2(X)$ has no finite semidefinite lift.
\end{thm}

\begin{proof}
Assume that a lift exists. By
Lemma~\ref{lem:recover}, $X$ is semialgebraic. We may
choose a point $p_0$ of the indicated patch at which
the functions of Lemma~\ref{lem:space} are $C^2$ in
a neighborhood. Fix a strict supporting height $H$.
Choose affine tangent coordinates $u=(u_1,\ldots,u_d)$
on ambient space by orthogonal projection onto
$T_{p_0}X$, centered at $p_0$, followed by an
invertible linear change. Projection has invertible
derivative along $X$ at the point, so there is a
local chart $p(u)$ in which $u(p(v))=v$.
Use the linear change to arrange
\begin{equation}\label{eq:Hex}
 H(p(u))=|u|^2+o(|u|^2).
\end{equation}
Choose a second affine function $K_1$ stationary and
zero at $p_0$ whose quadratic part $q_1$ in this chart
is independent of $D=|u|^2$.

By Theorem~\ref{th:pencil} there is a linear
combination $q$ of $D,q_1$ independent of $D$.
Use the same combination of $H,K_1$ to obtain an
affine function $K_0$ with
$K_0(p(u))=q(u)+o(|u|^2)$. Choose $L,Q,\eps$ from
that theorem with $W$ the identity. For $t>0$ form
the ambient polynomial
\begin{equation}\label{eq:ft}
 F_t=(H-t^2)^2+
      \big(K_0+t^2 L(u/t)\big)^2+\eps t^4 Q(u/t).
\end{equation}
Here $u$ is a column of affine functions on the whole
ambient space. In particular $t^2 L(u/t)$ is affine
with coefficients bounded for $0<t\le1$. The last term
has degree at most two with bounded coefficients in the
same range. Every $F_t$ belongs to the moment space at
order two, and its supremum norm on $X$ is uniformly
bounded.

On every fixed bounded set of $v$ the scaled values
satisfy the uniform limit
\begin{equation}\label{eq:ftlimit}
 t^{-4}F_t(p(tv))\longrightarrow
 (|v|^2-1)^2+(q(v)+L(v))^2+\eps Q(v).
\end{equation}
In particular the limit is strictly positive and is
not a sum of squares. It remains essential to verify
that the unscaled inequalities are valid before
applying Lemma~\ref{lem:scale}.

By \eqref{eq:dist} there is a constant $C$ with
$|u(x)|^2\le C H(x)$ everywhere on $X$. Since $Q$ has
degree at most two, there is a constant $C_1$ such that
\[
 |\eps t^4 Q(u/t)|\le C_1(t^4+t^2H).
\]
The linear term in $Q$ satisfies this estimate by
$2t^3|u|\le t^4+t^2|u|^2$. At a point with $F_t\le0$,
discard the second square to get
\[
 (H-t^2)^2\le C_1(t^4+t^2 H).
\]
Thus $s=H/t^2\ge0$ satisfies
$(s-1)^2\le C_1(1+s)$. This gives an upper bound
independent of $t$.

If there are bad points for arbitrarily small $t$,
take a sequence $t_i\to0$ and $x_i\in X$ with
$F_{t_i}(x_i)\le0$. We have $H(x_i)\to0$ and hence
$x_i\to p_0$ by compactness and uniqueness of the
zero. For large $i$ the points lie in the chart, and
$v_i=u(x_i)/t_i$ remain in a fixed ball. The limit
in \eqref{eq:ftlimit} has a strictly positive minimum
on that closed ball. Uniform convergence gives a
contradiction. Thus $F_t>0$ on $X$ for all sufficiently
small $t$.

Lemma~\ref{lem:scale} now forces the right side of
\eqref{eq:ftlimit} to be a sum of squares of
quadratics, contradicting Theorem~\ref{th:pencil}.
\end{proof}

\begin{cor}\label{cor:analytic2}
If $X$ is a compact connected real analytic embedded
manifold without boundary of dimension $d\ge3$ and
affine dimension at least $d+2$, then neither $M_2(X)$
nor the cone of quadratics nonnegative on $X$ has a
finite semidefinite lift.
\end{cor}

\begin{proof}
Apply Corollary~\ref{cor:two}, Theorem~\ref{th:local2}
and Proposition~\ref{prop:duality}.
\end{proof}

\subsection{Why strict support is useful}

There are two different scales in the preceding proof.
At the chart scale the lower-order perturbation $Q$
destroys the possibility of a sum of squares. Away
from that scale it might have either sign. Strict
support with a definite Hessian forces the only possible
bad points into the shrinking ball where the scaled
polynomial has been analyzed. A supporting function
that vanishes elsewhere on $X$ would not suffice for
this localization without a further argument.

The proof gives a more precise observation useful for
coordinate projections. Suppose a list of observables
contains all coordinates and their squared norm, and
on a nonempty smooth patch at each point one can
choose the tests \eqref{eq:ft} in the span of those
observables. Then the same nonexistence holds for the
convex hull of the retained list. It also suffices that
the coefficient of each omitted coordinate in the
expansion of the full test vanish identically after
combining the terms. The next application of this
principle will use a different positive definite
combination of the two squares.

\section{The cubic obstruction}\label{sec:higher}

At order three the available local expressions include
a product of a supporting height and a tangent quadratic.
This permits a different algebraic obstruction even if
there is only one normal direction. We give the details
because the fourth-degree terms of the limiting
polynomial must all come from ambient degree at most
three.

\subsection{A coefficient obstruction}

\begin{lem}\label{lem:cubic}
The polynomial
\[
 P_0(x,y,z)=(x^2+y^2)(x^2+z^2)+1-4xyz
\]
is nonnegative and is not a sum of squares of real
polynomials.
\end{lem}

\begin{proof}
The product contains $x^2y^2,x^2z^2,y^2z^2$ and $x^4$.
The first three terms together with $1$ have sum at
least $4|xyz|$ by the arithmetic-geometric mean
inequality. This proves nonnegativity.

Any squares in a representation could use only
polynomials of degree at most two. Homogenizing each
to degree two with variable $s$ would express
\begin{equation}\label{eq:homquartic}
 (x^2+y^2)(x^2+z^2)+s^4-4xyzs
\end{equation}
as the squared norm of a vector of quadratic forms.
Write $a_{ij}$ for the vector of coefficients of
the monomial $ij$, with unordered indices
$i,j\in\{x,y,z,s\}$. Thus no factor of two is included
in the notation for an off-diagonal monomial.

Missing $y^4,z^4$ give $a_{yy}=a_{zz}=0$.
Then the vanishing coefficients of $y^2s^2,z^2s^2$
give $a_{ys}=a_{zs}=0$. Comparing $x^4,s^4,y^2z^2$
gives
\[
 |a_{xx}|=|a_{ss}|=|a_{yz}|=1.
\]
The coefficient of $x^2s^2$ is zero, whence
\[
 |a_{xs}|^2=-2\ip{a_{xx}}{a_{ss}}\le2 .
\]
The coefficient of $xyzs$ can now only be
$2\ip{a_{xs}}{a_{yz}}$, of absolute value at most
$2\sqrt2$. This contradicts the coefficient $-4$.
\end{proof}

Expression \eqref{eq:homquartic} is the Choi--Lam
form in four variables with an additional $x^4$
term \cite{CL}. Adding a square to a nonsquare-sum
form can change its status. The direct coefficient
bound verifies the required conclusion for this
precise variant.

\subsection{Realizing the form by cubics}

\begin{thm}\label{th:cubics}
Suppose $X$ is compact and has a nonempty relatively
open $C^2$ manifold patch of dimension $d\ge3$ on
which every point admits a strict supporting height
on $X$. Then $M_k(X)$ has no finite semidefinite
lift for any $k\ge3$.
\end{thm}

\begin{proof}
It is enough to treat $k=3$, because higher orders
project onto that body. Assume a lift and choose a
point of simultaneous regularity as in the proof of
Theorem~\ref{th:local2}. For fixed $\eta>0$ choose
affine tangent coordinates $u=(x,y,z,w)$ in which the
height $H$ has quadratic part
\[
 D_\eta(u)=x^2+y^2+\eta^2z^2+|w|^2.
\]
This is possible by positive definiteness. Here $w$
has dimension $d-3$ and can be absent. The chart and
the implicit constants below are allowed to depend
on $\eta$. For fixed $\lambda>0$ use the cubic
\begin{equation}\label{eq:cubicambient}
 F_t=H(x^2+z^2)+\lambda H^2+t^4-4txyz .
\end{equation}
By \eqref{eq:dist}, $|u|^2\le C H$ globally.
Nonpositivity would imply
\[
 \lambda H^2+t^4\le C' t H^{3/2}.
\]
In particular $H$ would be positive at the point
and $H^{1/2}\le C't/\lambda$. Thus, along any sequence
of such points for $t\to0$, the points approach the
center of the chart with $|u|/t$ uniformly bounded.

On bounded subsets of the rescaled coordinates
$v=(x,y,z,w)$ the limit of $t^{-4}F_t(p(tv))$ is
\begin{equation}\label{eq:cubiclimit}
 D_\eta(v)(x^2+z^2)+\lambda D_\eta(v)^2+1-4xyz .
\end{equation}
The convergence is uniform on each fixed closed ball.
The expression dominates $P_0(x,y,z)+\lambda D_\eta(v)^2$
and is strictly positive everywhere, including at the
origin. As before this rules out all nonpositive
values on $X$ for sufficiently small $t$. The ambient
coefficients of \eqref{eq:cubicambient} remain bounded
for fixed $\eta,\lambda$. Lemma~\ref{lem:scale} gives a
sum of squares for \eqref{eq:cubiclimit}.

Restrict to $w=0$. This gives a sum of squares of
quadratics in the same three formal variables for every
$\eta,\lambda>0$. We may now take $\eta=\lambda=1/j$
and send $j$ to infinity in coefficient space.
Closedness proved after Lemma~\ref{lem:scale} would
make $P_0$ a sum of squares, contrary to
Lemma~\ref{lem:cubic}.
\end{proof}

The order of limits in this proof is relevant. The
Taylor expansion and the localization take place
at fixed positive $\eta,\lambda$. Only after
deriving a polynomial identity at those parameters do
we pass to the degenerate quadratic form and remove
the regularization. There is no claim of a uniform
radius in the original chart for this last passage.

\begin{proof}[Proof of Theorem~\ref{th:manifold}]
The quadratic case is Corollary~\ref{cor:analytic2}.
For a compact $C^2$ manifold without boundary,
Lemma~\ref{lem:support} supplies the patch needed for
Theorem~\ref{th:cubics}. This proves the remaining
claims.
\end{proof}

\subsection{An even fourth-order version}

For later use we give a consequence in which only
even moments are observed. For the unit sphere in
$\R^n$ define
\[
 E_4(n)=\conv\{q^{\otimes4}: |q|=1\}.
\]
Contracting two tensor indices with the Euclidean
metric recovers $qq\trans$, and contracting again
recovers the constant one. The odd moments cannot be
obtained in this way.

\begin{prop}\label{prop:even}
For $n\ge4$, $E_4(n)$ has no finite semidefinite lift.
\end{prop}

\begin{proof}
A supposed lift gives a regular patch on the parameter
sphere by Lemma~\ref{lem:space}. Use an orthogonal
change so that a point of regularity is the last
coordinate vector. Write a point as $(x,y,z,w,s)$,
where $w\in\R^{n-4}$. Consider the homogeneous quartic
\[
 F_t=(x^2+y^2)(x^2+z^2)+t^4s^4-4txyzs .
\]
This function of the parameters is a linear objective
on $E_4(n)$. It is nonnegative everywhere by the
arithmetic-geometric mean inequality, or by substituting
$ts$ for $s$ in \eqref{eq:homquartic}. Its coefficients
remain bounded. Use the upper hemisphere chart with
coordinates $(x,y,z,w)$. Upon putting those coordinates
equal to $tv$, the last coordinate tends uniformly to
one on every bounded $v$-set. Division by $t^4$ gives
the limit $P_0(x,y,z)$, independent of $w$.
The local lemma and restriction to $w=0$ contradict
Lemma~\ref{lem:cubic}.
\end{proof}

This is also a special case of the obstruction to
semidefinite representation for nonnegative forms
\cite{Sch}, by cone duality. The elementary argument
here shows precisely which fourth moments are used
in the later rotation application.

\section{Compact orbits}\label{sec:orbits}

\subsection{The affine sphere of an orbit}

Let $G$ be a compact Lie group, possibly disconnected,
acting continuously and linearly on a finite-dimensional
real $V$. Average any positive definite inner product
over $G$ to obtain a $G$-invariant one. We use the
standard structure and representation theory of
compact Lie groups \cite{BtD,Knapp}. In particular the
action is real analytic. The orbit $X=Gp$ is an
embedded real analytic manifold without boundary.
For completeness, the stabilizer $G_p$ is closed and
the map $G/G_p\to V$ is one-to-one with injective
derivative, since the kernel of the orbit derivative
is the Lie algebra of the stabilizer. Exponentiating
a complement to this algebra gives analytic charts.
Compactness of the quotient gives an embedding.

Let $\overline p=\int_G gp\,dg$ with normalized Haar
measure. This point is in the affine hull and is fixed
by $G$. Thus
\begin{equation}\label{eq:orbitsphere}
 |x-\overline p|=|p-\overline p|\qquad(x\in X).
\end{equation}
For positive-dimensional $X$ this is a sphere of
positive radius in $\aff X$. The argument applies to
any connected component by averaging over the identity
component $G^\circ$ instead. Indeed $G^\circ$ has finite
index, its translates of an orbit are either disjoint or
equal, and the finitely many resulting connected compact
sets are the components. They have the same dimension.

We will also use the semialgebraicity of these orbits.
It follows even without any hypothesis about a lift.
For $y\notin X$ the disjoint compact orbits $Gy$ and
$X$ admit a separating continuous function on their
union with values one and zero respectively. Approximate
this function uniformly to within $1/3$ by a real
polynomial using Stone--Weierstrass. Averaging the
polynomial over $G$ yields an invariant polynomial of
the same degree bound, by averaging each coefficient.
It takes different constant values on the two orbits.
Subtracting the value on $X$ yields a polynomial
vanishing on $X$ and nonzero at $y$. The ideal
generated by this family as $y$ varies is finitely
generated by the Hilbert basis theorem. Its real zero
set is exactly $X$.

\subsection{The positive case and its least order}

We give a description of the sphere body and a
slightly more general fact needed later. All rank
statements refer to real symmetric matrices.

\begin{lem}[Two affine constraints]\label{lem:two}
Let $S$ be a nonempty compact affine slice of
$\SSS_+^r$ specified by at most two scalar equations.
Every extreme point has rank at most one.
\end{lem}

\begin{proof}
If a feasible $Z$ has rank $s\ge2$, the vector
space of symmetric matrices supported on its image
has dimension $s(s+1)/2\ge3$. There is a nonzero
member $U$ annihilated by the linear parts of the
two equations. On its image $Z$ is positive definite.
For sufficiently small $\tau>0$, both $Z+\tau U$
and $Z-\tau U$ are positive semidefinite and feasible.
Their midpoint is $Z$. This excludes extremality.
\end{proof}

\begin{prop}\label{prop:sphere}
For the unit sphere in $\R^n$, $n\ge2$, the quadratic
moment body is exactly \eqref{eq:sphereintro}. Its
least lift order is $n+1$.
\end{prop}

\begin{proof}
Every generating matrix is
$(1,p\trans)\trans(1,p\trans)$ with $|p|=1$ and
satisfies the constraints. The whole slice is compact
because all matrices are positive semidefinite with
fixed trace two. The two scalar constraints fix the
top entry and the trace of the bottom block. By
Lemma~\ref{lem:two} the extreme points have rank at
most one, and rank zero is impossible. Any rank-one
point has a generator with leading coordinate one
after an overall sign change. The other coordinates
have norm one. A compact convex set in finite
dimensions is the convex hull of its extreme points
\cite{Bar}, proving equality.

The slice contains $\diag(1,I_n/n)$, so its affine
dimension is the dimension of the space of symmetric
matrices of order $n+1$ minus two. It exceeds the
dimension of $\SSS^n$ since
\[
 \frac{(n+1)(n+2)}2-2-\frac{n(n+1)}2=n-1>0.
\]
An affine image cannot increase affine dimension.
This proves the lower bound even for unrestricted
lifts.
\end{proof}

The same order works in a larger ambient space
containing an affine copy of the sphere. To see this,
let $p\mapsto Ap+b$ be injective on the whole
$n$-space. The mean and second moment transform by
\[
 m\longmapsto Am+b,\qquad
 Q\longmapsto AQA\trans+(Am)b\trans+b(Am)\trans+bb\trans .
\]
An affine left inverse gives the reverse transformation.
All extra coordinates can therefore be imposed by
affine relations.

\subsection{Proof for connected and disconnected orbits}

\begin{proof}[Proof of Theorem~\ref{th:orbit}]
Suppose first that $X$ is connected, of dimension
$d\ge3$ and affine dimension $m$. Equation
\eqref{eq:orbitsphere} places $X$ on an $(m-1)$-sphere.
If $m=d+1$, the inclusion has invertible derivative,
so $X$ is open in that sphere. It is closed there by
compactness and the sphere is connected. Thus $X$
is the sphere in the averaged metric.
Proposition~\ref{prop:sphere} and affine invariance
give the stated order and a spectrahedron at $k=2$.
If $m\ge d+2$, Corollary~\ref{cor:analytic2} excludes
a finite lift at order two. In every case
Theorem~\ref{th:cubics} excludes all higher orders.

Now let $X$ be disconnected. Cubic and higher moments
are still excluded by the same local argument. If a
component $X_0$ is not an ellipsoid surface, its own
affine dimension is at least $d+2$ by the connected
argument. On a nonempty open part of that component
there are at least two independent normal Hessians by
Corollary~\ref{cor:two}. Affine extensions to the whole
space preserve this independence. Use the support
\eqref{eq:radial} on the common sphere of
\eqref{eq:orbitsphere}, translated to the common
barycenter. This height has positive definite Hessian
on the component and a unique zero on all of $X$.
The patch is relatively open in $X$ and
Theorem~\ref{th:local2} applies.

If every component is an ellipsoid surface, take one
copy of the sphere description per component. In block
$i$ replace the top entry and lower trace by a common
weight $\lambda_i\ge0$, impose $\sum_i\lambda_i=1$,
and use positive semidefinite blocks. A block of weight
zero vanishes by its trace. A positive block divided by
its weight is a sphere moment matrix. Apply the linear
maps on moments including the constant coordinate for
the respective affine embeddings and sum. This is
exactly the convex hull of the union of the component
bodies. All constraints define a finite lift.
\end{proof}

\subsection{Testing the dimension condition}

For computationally simple representations the orbit
dimension and affine span can be determined without
a parametrization of the moment body. We give two
examples of how the criterion works on orbits for
which the ordinary convex hull has a familiar matrix
description.

\begin{example}[Fixed-rank projectors]
For $1\le j<n$ let $X$ be the real orthogonal
projections of rank $j$ on $\R^n$. The connected
group $\SO(n)$ acts transitively by conjugation. This
follows by choosing two orthonormal bases adapted to
the images and kernels and adjusting the sign of one
basis vector. The stabilizer has Lie algebra
$\mathfrak{so}(j)\oplus\mathfrak{so}(n-j)$, giving
dimension $j(n-j)$ for $X$.

The affine span is the hyperplane of trace $j$ in
$\SSS^n$. In fact coordinate projectors differing in
one index give the diagonal differences, and rotating
a selected and an unselected coordinate by opposite
angles $\pm\pi/4$ gives their symmetric off-diagonal
matrix unit by subtraction. Thus
\[
 m-d=n(n+1)/2-1-j(n-j)\ge n^2/4+n/2-1 .
\]
If $j(n-j)\ge3$, then $n\ge4$ and the codimension is
at least two. Theorem~\ref{th:orbit} rules out a
lift of the full quadratic body. In contrast the
ordinary convex hull is $0\preceq P\preceq I$ with
$\tr P=j$. Indeed the eigenvalue polytope is a cube
cut by an integral sum, whose extreme points are
zero-one vectors.
\end{example}

\begin{example}[Real frames]
The $n$ by $j$ matrices with orthonormal columns,
$1\le j<n$, form one $\SO(n)$ orbit by left
multiplication. Its affine span is the full matrix
space. Changing the sign of a single column in a
coordinate frame and subtracting gives every unit
matrix, and the negative frame is allowed. The orbit
has dimension $nj-j(j+1)/2$, by subtracting the
dimension of the stabilizer $\SO(n-j)$ from that of
$\SO(n)$. Whenever this dimension is at least three,
the quadratic body lifts exactly for $j=1$. This
example records all pairwise products of entries of
a frame, rather than just the column inner products
which are fixed by definition.
\end{example}

\section{Products of spheres}\label{sec:products}

The full quadratic moments of a product retain the
marginal means, marginal second moments and all cross
moments. We first compare three versions in which one
or another set of coordinates is omitted. We then turn
to sparse observations of the cross moments.

\subsection{Full and marginal data}

Let $a_i\ge2$ for $1\le i\le s$ and put
\[
 X=\prod_{i=1}^s S^{a_i-1},\qquad
 n=\sum_i a_i,\qquad d=n-s .
\]
This product is a connected orbit of the product of
orthogonal groups and has affine hull $\R^n$. For the
last assertion one may change the sign in one component
and take differences. The resulting vectors span each
coordinate block. If $d\ge3$ and $s\ge2$, the affine
codimension is at least two, so $M_2(X)$ has no finite
semidefinite lift.

Omitting all cross moments gives exactly the Cartesian
product of the marginal moment bodies, since marginal
laws can be realized jointly by taking their product.
This is a spectrahedron by Proposition~\ref{prop:sphere}.
The distinction can be seen even in the first few
constraints of the full problem. For two vectors the
matrix
\[
 \begin{pmatrix}
 1&m_1\trans&m_2\trans\\
 m_1&Q_1&C\\
 m_2&C\trans&Q_2
 \end{pmatrix}
\]
must be positive semidefinite with $\tr Q_1=\tr Q_2=1$.
These necessary conditions do not give an exact
description. In fact no finite number of extra
semidefinite constraints with auxiliary variables
can make them exact for $a_1+a_2\ge5$.

For an elementary illustration of the failure of just
these constraints, choose unit vectors $u_i$ in
three different directions of the plane at angles
$0,2\pi/3,4\pi/3$. Their Gram matrix has diagonal one
and pairwise entries $-1/2$. Place it on the constant
coordinate and one coordinate of each block, and put
zero on all other rows and columns. This is feasible
for the stated constraints. In any representing law,
the zero second moments in the unused coordinates
force them to vanish almost surely, so the two marked
coordinates must be signs $\xi,\zeta$. The proposed
matrix forces
\[
 \mathbb E(1+\xi+\zeta)^2=0 ,
\]
although $1+\xi+\zeta$ is always an odd integer.
This example rules out the simple matrix description
already for two circles. It leaves the existence of
more general lifts undecided.

\subsection{Homogeneous quadratic moments}

If we forget the means instead, the relevant body is
\[
 B(a_1,\ldots,a_s)=\conv\{rr\trans:r\in X\}.
\]
Place all $s$ vectors in one column $r$ with the
indicated block structure. Let $Z_{ii}$ denote the
$i$th principal block.

\begin{prop}\label{prop:block}
For $s=1,2$, the body $B(a_1,\ldots,a_s)$ is exactly
\begin{equation}\label{eq:block}
 Z\succeq0,\qquad \tr Z_{ii}=1\quad(1\le i\le s).
\end{equation}
Its least lift order is $n$. For any $s\ge3$, if one
can delete one factor leaving total sphere dimension
at least three, there is no finite lift of $B$.
\end{prop}

\begin{proof}
When $s\le2$, compactness follows from $\tr Z=s$.
The rank-one extreme point argument of
Lemma~\ref{lem:two} gives exactly the generators.
The matrix with diagonal blocks $I_{a_i}/a_i$ and
all cross blocks zero is positive definite. Thus the
affine dimension is $n(n+1)/2-s$, exceeding that of
$\SSS^{n-1}$ because $n>s$. This proves the order.

For the negative assertion suppose the last factor
can be deleted. In $B$ take the exposed face with the
first diagonal entry of the last block equal to one.
The defining functional is bounded above by one at
all generators and attains one precisely when
$r_s=\pm e_1$. Every point of the face is a convex
combination of these maximizing generators. Changing
all signs together leaves $rr\trans$ unchanged, so
we may arrange that $r_s=e_1$. The cross entries with
this coordinate are the first moments of all the
other factors. The image on the retained coordinates
is therefore their entire quadratic moment body. It
has no finite lift since there are at least two
remaining factors and their dimension is at least
three. A lift passes to an exposed face by imposing
the exposing equality and to an affine image by
composition. This proves the assertion.
\end{proof}

This argument leaves the homogeneous problem for
three circles aside. It uses no choice of signs on
a general moment matrix. The choice of signs is made
only at rank-one generators on a specified face.

\subsection{A two-factor decomposition with few atoms}

In the finite homogeneous case with two blocks, every
feasible matrix is in fact a mixture of as many
generators as its rank. This refines the convexity
argument and makes the role of the two trace
constraints explicit.

\begin{lem}\label{lem:diagonal}
If $D$ is real symmetric of trace zero on $\R^r$,
there is an orthonormal basis $v_1,\ldots,v_r$
with $v_i\trans D v_i=0$ for every $i$.
\end{lem}

\begin{proof}
For $D=0$ take any basis. Otherwise there are positive
and negative eigenvalues, so a unit vector with
quadratic value zero exists on the circle joining two
corresponding orthogonal eigenvectors. The compression
to its orthogonal complement again has trace zero.
Induction on $r$ proves the statement.
\end{proof}

\begin{prop}\label{prop:atoms}
Take two blocks of any positive sizes $a,b$, including
the possibility of a block of size one. In the slice
\eqref{eq:block}, the minimum number of rank-one
generators in a convex representation of $Z$ equals
$\rank Z$.
\end{prop}

\begin{proof}
Write $Z=UU\trans$ with $U$ having $r=\rank Z$
independent columns, partitioned in row blocks $U_1,U_2$.
Then $D=U_1\trans U_1-U_2\trans U_2$ has trace zero.
Apply Lemma~\ref{lem:diagonal}. The columns $Uv_i$
of the new factorization satisfy
\[
 |U_1v_i|^2=|U_2v_i|^2=:\lambda_i.
\]
Every $\lambda_i$ is positive by independence of
columns, and $\sum_i\lambda_i=\tr Z_{11}=1$.
Put $r_i=Uv_i/\sqrt{\lambda_i}$. Then both blocks of
$r_i$ have norm one, and $Z=\sum_i\lambda_i r_i r_i\trans$.
Fewer than $r$ rank-one matrices cannot sum to a
matrix of rank $r$.
\end{proof}

Using a first block of size one and an overall sign
change gives the same atomic formula for the sphere
moment matrix \eqref{eq:sphereintro}. For one block
of arbitrary size with trace one the spectral
decomposition gives the analogous statement. These
formulas will also determine the number of terms in
specific channel mixtures.

\section{Partial cross moments}\label{sec:sparse}

We now show how to restrict the mixed observables
drastically while keeping the obstruction from the
two normal directions. Throughout this section
$a,b\ge2$ and $a+b\ge5$. Write $r,s$ for points of
the two spheres and $p,q$ for the centers of tangent
charts on them.

\subsection{A criterion at a pair of points}

Consider the following condition on
$\LL\subset\R^{a\times b}$. On a nonempty open
subset of $S^{a-1}\times S^{b-1}$, for each $(p,q)$
there is a matrix
\begin{equation}\label{eq:arrow}
 C=p v\trans+u q\trans+\gamma p q\trans\in\LL,\qquad
 0\ne u\perp p,\qquad 0\ne v\perp q,\qquad\gamma\in\R .
\end{equation}
Continuity of the choices is unnecessary. In bases
starting at $p,q$ this means that $C$ is supported
on the first row and first column, with nonzero
entries off their intersection on each. The bases
in this description vary with the chart center.

\begin{thm}\label{th:arrow}
Condition \eqref{eq:arrow} implies that
$\MM_{a,b}(\LL)$ has no finite semidefinite lift.
\end{thm}

\begin{proof}
Assume a lift. Transposing all matrices and exchanging
the two spheres preserves condition \eqref{eq:arrow},
so we can take $a\ge3$. The observables
\eqref{eq:jointintro} are a polynomial list on a
semialgebraic set. Choose $(p,q)$ in the indicated
open subset where Lemma~\ref{lem:space} gives
simultaneous regularity. Fix one matrix $C$ as in
\eqref{eq:arrow} there.

\smallskip
\noindent\emph{Tangent coordinates.}
Take unit vectors $e=u/|u|$ and $f=-v/|v|$ and
a second unit tangent vector $e'$ at $p$ perpendicular
to $e$. Complete to orthonormal tangent bases at
$p,q$. Write
\[
 x=e\trans r,\qquad y=(e')\trans r,\qquad z=f\trans s
\]
and let $w_1,w_2$ denote the remaining tangent
coordinates on the two factors. The orthogonal
projections to these coordinates give local
charts. Use the heights
\[
 H_1=2(1-p\trans r),\qquad H_2=2(1-q\trans s).
\]
These are the squared chordal distances to the
centers. In rescaled tangent coordinates, with
$t$ tending to zero, we have
\begin{align*}
 H_1/t^2&\longrightarrow x^2+y^2+|w_1|^2=:D_1,\\
 H_2/t^2&\longrightarrow z^2+|w_2|^2=:D_2.
\end{align*}
Here and in the limits below a tangent coordinate on
the right is the rescaled coordinate, so the original
coordinate is $t$ times it. The assertions follow
from $2(1-\sqrt{1-\tau})=\tau+O(\tau^2)$ near zero.

\smallskip
\noindent\emph{Eliminating unwanted products.}
Use the repeated-eigenvalue construction from
\eqref{eq:Brep}, with the full forms
$D=D_1+D_2$ and $q_{\rm form}=-D_2$. In variables
$X,Y,Z,w_1,w_2$ let
\begin{align*}
 A&=X^2+Y^2+|w_1|^2+Z^2+|w_2|^2-1,\\
 B&=-Z^2-|w_2|^2+Z+hX+\delta .
\end{align*}
Here $h=1/8$ and choose $\delta>\delta_*$ as in
that construction with degree bound two. We may use
$Q_0+C_0(|w_1|^2+|w_2|^2)$ from \eqref{eq:Qextend},
where $Q_0=1/2-Z$.

Replace $(A,B)$ by $(A+B,-B)$ and translate by
\[
 X=x-h/2,\qquad Y=y,\qquad Z=z+1/2 .
\]
The equations and perturbation become
\begin{align}
 A+B &=D_1+z+c_1,\qquad c_1=\delta-\tfrac12-h^2/4,
 \nonumber\\
 -B  &=D_2-hx+c_2,\qquad c_2=h^2/2-\tfrac14-\delta,
 \label{eq:translated}\\
 Q&=-z+C_0(|w_1|^2+|w_2|^2).\nonumber
\end{align}
In particular the first equation contains a linear
term only from the second factor, and the second
one only from the first. Both have lost their
same-factor linear terms. This makes it possible to
avoid creating an extra mixed term in $xz$ when
squaring.

Let $\alpha=|v|>0$, $\beta=|u|/h>0$. By
Theorem~\ref{th:pencil} and
Remark~\ref{rem:weights} we can fix $\eps>0$ so that
\begin{equation}\label{eq:projectedlimit}
 \alpha(D_1+z+c_1)^2+\beta(D_2-hx+c_2)^2+\eps Q
\end{equation}
is strictly positive and is not a sum of polynomial
squares.

\smallskip
\noindent\emph{Exact membership in the observed space.}
In the original ambient coordinates use the polynomials
\begin{align}
 F_t={}&\alpha(H_1+t z+c_1t^2)^2+
          \beta(H_2-thx+c_2t^2)^2\nonumber\\
       &+\gamma tH_1H_2
        +\eps\big(-t^3 z+C_0t^2(|w_1|^2+|w_2|^2)\big).
 \label{eq:observed}
\end{align}
The factor of four from the chordal
height normalizations occurs in every term of the
bilinear part in $r,s$. Its matrix is
\[
 4t\big(-\alpha p f\trans+\beta h e q\trans+
              \gamma p q\trans\big)=4t C .
\]
All other terms are constants or marginal polynomials
of degree at most two. Thus the chosen $F_t$ are
linear objectives on exactly the data in
\eqref{eq:jointintro}. Their coefficients are bounded
for $0<t\le1$.

\smallskip
\noindent\emph{Global validity.}
At rescaled chart points $H_1 H_2=O(t^4)$ on bounded
sets, so the term with $\gamma t$ disappears after
division by $t^4$. The scaled limit is exactly
\eqref{eq:projectedlimit}. To use that limit we
must exclude bad points outside the chart despite
the extra term of unspecified sign.
Put $H=H_1+H_2$. The elementary inequality
$(A+B)^2\ge A^2/2-B^2$ and the bounds
\[
 x^2+y^2+|w_1|^2\le H_1,\qquad z^2+|w_2|^2\le H_2
\]
give, for constants $c>0$ and $C_1$ independent of $t$,
\[
 F_t\ge c(H_1^2+H_2^2)-|\gamma|t H_1H_2
           -C_1(t^2 H+t^4).
\]
For the linear perturbation use
$t^3|z|\le(t^4+t^2H_2)/2$. Since
$2H_1H_2\le H_1^2+H_2^2$, for small $t$ the first
two terms on the right dominate a positive multiple
of $H^2$. Nonpositivity forces $H=O(t^2)$. Thus any
sequence of bad points as $t\downarrow0$ approaches
$(p,q)$ with bounded rescaled tangent coordinates.
The strictly positive limit gives a contradiction
by uniform convergence on that ball.

We have nonnegative functions in the prescribed space
for all small $t$. Lemma~\ref{lem:scale} would make
\eqref{eq:projectedlimit} a sum of squares, which
finishes the proof.
\end{proof}

\subsection{Linear conditions on the measurement space}

\begin{proof}[Proof of Theorem~\ref{th:cross}]
First suppose a row and column are available. Equivalently
there are fixed nonzero $u_0,v_0$ with
\[
 u_0(\R^b)\trans+\R^a v_0\trans\subset\LL .
\]
At a pair $(p,q)$ with neither $p$ parallel to $u_0$
nor $q$ parallel to $v_0$, the matrix
$p v_0\trans+u_0 q\trans$ has the form
\eqref{eq:arrow}. Project $u_0,v_0$ onto the respective
tangent spaces, putting the remaining terms into
$\gamma p q\trans$. The excluded pairs leave a
nonempty open set.

Next suppose $\codim\LL<\min(a,b)$. At any pair
$(p,q)$ the space
\[
 \mathcal T_{p,q}=p(\R^b)\trans+\R^a q\trans
\]
has dimension $a+b-1$. Its intersection with $\LL$
has dimension at least $\max(a,b)$. If $\LL$ is the
full matrix space the first case applies. Otherwise
there is a nonempty open set of pairs with
$p q\trans\notin\LL$, since rank-one unit products
span the matrix space. At each such pair the intersection
cannot be contained in either $p(\R^b)\trans$ or
$\R^a q\trans$. Such containment, by dimension, would
force equality with that space and thus inclusion of
$p q\trans$. A real vector space cannot be the union
of two proper linear subspaces. Choose a matrix in the
intersection outside both. Its decomposition in the
two adapted bases satisfies \eqref{eq:arrow}.

Finally if $\LL$ contains the symmetric matrices, use
$pp\trans+qq\trans$ for pairs with $p,q$ linearly
independent in the common Euclidean space. Its two
required tangent vectors are $p-(p\trans q)q$ and
$q-(p\trans q)p$. Each is nonzero. Apply
Theorem~\ref{th:arrow} in the three cases. The assertion
for $\LL=0$ follows from the product of marginal
descriptions.
\end{proof}

The condition on codimension concerns arbitrary linear
measurements. In particular the lost coordinates need
not be individual entries of the cross moment matrix.
For coordinate measurements one can sometimes retain
considerably less information.

\subsection{A graph test and three measured entries}

Let $E\subset\{1,\ldots,a\}\times\{1,\ldots,b\}$ be
the observed positions and $\LL_E$ the span of their
matrix units. Form the bipartite graph $\Gamma$ on all
row and column indices with edges the \emph{unobserved}
positions, including isolated vertices in its vertex set.

\begin{prop}\label{prop:graph}
If at least two components of $\Gamma$ meet the row
side and at least two components meet the column side,
then $\MM_{a,b}(\LL_E)$ has no finite semidefinite
lift.
\end{prop}

\begin{proof}
Assign pairwise distinct real numbers to the components
and write $s_i$ for the assigned number at row $i$ and
$t_j$ for that at column $j$. Choose $(p,q)$ with all
coordinates nonzero. The matrix
\[
 C_{ij}=p_i q_j(s_i-t_j)
\]
vanishes at every unobserved position. It equals
$u_0 q\trans+p v_0\trans$ where $(u_0)_i=p_i s_i$
and $(v_0)_j=-q_j t_j$. The assumption guarantees
$u_0$ is not proportional to $p$ and $v_0$ is not
proportional to $q$. Projecting these vectors as
before proves \eqref{eq:arrow} on an open set.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.92cm,y=.78cm,font=\small]
\foreach \x/\lab in {0/observed,5/omitted}{
 \node[ink] at (\x+1,3.75) {\lab};
 \foreach \v in {0,1,2}{
  \fill[sea] (\x+2,1.4*\v) circle(2pt);
  \node[right,ink] at (\x+2,1.4*\v) {$\pgfmathparse{int(3-\v)}\pgfmathresult$};
 }
 \foreach \v in {0,1}{
  \fill[brick] (\x,.7+1.4*\v) circle(2pt);
  \node[left,ink] at (\x,.7+1.4*\v) {$\pgfmathparse{int(2-\v)}\pgfmathresult$};
 }
}
\draw[sea,very thick] (2,2.8)--(0,2.1)--(2,1.4) (0,.7)--(2,0);
\draw[ink,thick,dashed] (7,2.8)--(5,.7)--(7,1.4) (5,2.1)--(7,0);
\end{tikzpicture}
\caption{Three entries for a circle and a two-sphere. In
the omitted graph both sides meet two components.
The criterion depends on the pattern of observations.}
\label{fig:edges}
\end{figure}

The pattern in Figure~\ref{fig:edges} leads to a
dimension-independent example. Embeddings into larger
matrix sizes are justified by exposed faces.

\begin{cor}\label{cor:three}
Suppose $E$ contains, up to independent permutations
and a possible interchange of the two sides, one of the sets
\[
 \{(1,1),(1,2),(2,3)\},\qquad
 \{(1,1),(2,2),(3,3)\}.
\]
Then $\MM_{a,b}(\LL_E)$ has no finite semidefinite lift.
\end{cor}

\begin{proof}
First drop any other observed cross terms by projection.
Given linear subspaces $U\subset\R^a$, $V\subset\R^b$,
we may restrict to points in $U\times V$ with both
norms one by imposing
\[
 \mathbb E\,|\operatorname{proj}_{U^\perp}r|^2+
 \mathbb E\,|\operatorname{proj}_{V^\perp}s|^2=0 .
\]
This is an exposed face because the marginal quadratics
are available and the expression being averaged is
nonnegative. Coordinates in orthonormal bases of
$U,V$ and their marginal second moments can be
recovered by linear maps on the data.

For the first pattern, retain the indicated two row
and three column axes. In those dimensions the missing
positions are $(1,3),(2,1),(2,2)$, giving the two
components of Proposition~\ref{prop:graph}.
For the second pattern retain as row space the span of
$(e_1+e_2)/\sqrt2,e_3$ and as column space the first
three coordinate axes. On this face the first and
second measured products use the same first row
coordinate, each multiplied by $1/\sqrt2$.
Rescaling gives the first pattern, so the same
obstruction applies.
\end{proof}

In particular three scalar cross measurements can
suffice as soon as the factors have dimensions at least
one and two respectively. No assertion of necessity
for the number three is used here. The test concerns
coordinate data together with both sets of marginal
moments, including means.

\subsection{From shells to solid bodies}

Let $B^a$ and $B^b$ denote the closed Euclidean unit
balls. Define $\widehat{\MM}_{a,b}(\LL)$ by the same
list \eqref{eq:jointintro} on their product.

\begin{cor}\label{cor:solid}
In each negative case above,
$\widehat{\MM}_{a,b}(\LL)$ has no finite semidefinite
lift. The same conclusion holds for any compact
parameter set containing the product of spheres and
contained in $B^a\times B^b$.
\end{cor}

\begin{proof}
The exposed face on which
$\mathbb E(|r|^2+|s|^2)=2$ consists precisely of
mixtures supported on the product of spheres. The
observed marginal second moments expose it.
\end{proof}

In contrast the single-ball moment body is
\[
 \begin{pmatrix}1&m\trans\\m&Q\end{pmatrix}\succeq0,
 \qquad\tr Q\le1 .
\]
To see this, the slice is compact, and at a point of
rank at least two one can perturb in both signs
preserving even the current value of $\tr Q$ by
the argument of Lemma~\ref{lem:two}. Rank-one points
are the generators from the ball. Thus the difference
between joint and marginal measurements persists even
for compact parameter sets with interior.

\section{Quaternion and rotation moments}\label{sec:rot}

For the applications to mixtures of conjugations we
need the precise amount of information retained by
real rotations and their tensor products. The key
feature of the double cover by unit quaternions is
that \emph{all} the homogeneous second moments of a
quaternion can be read from its action on the three
imaginary directions and the constant coordinate.

\subsection{Coordinates and a linear inverse}

Use real coordinates $q=(a,b,c,d)$ on $\R^4$. Put
\begin{equation}\label{eq:quaternion}
 U(q)=
 \begin{pmatrix}
 a+ib&c+id\\
 -c+id&a-ib
 \end{pmatrix}.
\end{equation}
Here $i^2=-1$. This parametrizes $\SU(2)$ by $S^3$.
Indeed the first column determines a unique orthogonal
unit second column with determinant one. The
coefficient matrices $E_0,E_1,E_2,E_3$ of $a,b,c,d$
form a complex basis of $M_2(\C)$. The diagonal
entries determine the first two complex coefficients
by sum and difference, and the off-diagonal entries
determine the other two.

The last three coefficient matrices obey the quaternion
multiplication relations. Each squares to $-I$,
$E_1E_2=E_3$, with cyclic versions and reversed signs
on reversing the order. Regard the real span of
$E_1,E_2,E_3$ as $\R^3$. It is the Lie algebra
$\mathfrak{su}(2)$ with its Euclidean metric from
$-\tr(XY)/2$. Conjugation by $U(q)$ fixes the
identity and acts by a rotation $R(q)$ on this span.
The image is all of $\SO(3)$. For example the kernel
consists of the scalar matrices $\pm I$, since the
four coefficient matrices span the matrix algebra.
The differential is therefore injective, giving an
open subgroup of $\SO(3)$ of dimension three. The
latter group is connected.

Writing $z=(b,c,d)\trans$, direct multiplication gives
\begin{equation}\label{eq:rotation}
 R(q)=(a^2-|z|^2)I_3+2zz\trans+2a[z]_\times ,
\end{equation}
where $[z]_\times w=z\times w$ in the oriented
imaginary basis. To verify the formula, multiply
$(a,z)(0,w)$ as
$(-\ip{z}{w},aw+z\times w)$ and then multiply by
$(a,-z)$. The scalar part cancels. Using
$(z\times w)\times z=|z|^2 w-\ip{z}{w}z$ yields
the displayed imaginary component.

For $|q|=1$ the inverse linear formulas on the
augmented list $(1,R)$ are
\begin{align}
 a^2&=(1+\tr R)/4,\nonumber\\
 a[z]_\times&=(R-R\trans)/4,\nonumber\\
 zz\trans&=\tfrac14(R+R\trans)
              -\tfrac12(2a^2-1)I_3 .
 \label{eq:inverse}
\end{align}
This recovers $qq\trans$ without choosing a lift of
the rotation through the double cover. Conversely
\eqref{eq:rotation} recovers $R$ linearly from
$qq\trans$. We obtain an affine isomorphism of
$\conv\SO(3)$ with the trace-one slice of $\SSS^4_+$,
a familiar special case of the descriptions in
\cite{SPW}.

\subsection{Two copies change the answer}

Section~10.2 of \cite{Ganz} already proves that the second tensor
power of rotations recovers all quartic moments of a unit quaternion
and hence that the body in Proposition~\ref{prop:rotation} has no
finite semidefinite lift. We include the argument to make the
reduction explicit.

\begin{prop}\label{prop:rotation}
The body
\[
 \mathcal R_2=\conv\{R\otimes R:R\in\SO(3)\}
\]
has no finite semidefinite lift.
\end{prop}

\begin{proof}
The entries of $R\otimes R$ include all products of
two entries of $R$. For rotations, the matrix of
cofactors equals $R$ since $\det R=1$ and
$R^{-1}=R\trans$. Each entry of $R$ is thus a
difference of two such products. The constant can
also be recovered by the sum of the squared entries
in one column. In particular every polynomial of
degree at most two in the entries of $R$ is a linear
functional of $R\otimes R$ on the generating set.

Each entry of $qq\trans$ is affine in $R$ by
\eqref{eq:inverse}. Hence every entry of $q^{\otimes4}$
is one of the linear functionals just described.
This sends $\mathcal R_2$ onto $E_4(4)$ since the
unit quaternions cover the rotation group and
changing sign leaves fourth powers unchanged.
Proposition~\ref{prop:even} excludes a lift.
\end{proof}

The use of the cofactor identity on the generating
set is deliberate. A general member of $\conv\SO(3)$
need not satisfy that identity. Only the resulting
linear map on products is applied to mixtures.

\begin{cor}\label{cor:rotationpowers}
For every integer $k\ge2$, the convex hull of
$R^{\otimes k}$ over $\SO(3)$ has no finite
semidefinite lift.
\end{cor}

\begin{proof}
The cofactor map just used is a fixed linear map
taking $R\otimes R$ to $R$. Apply it to two tensor
factors at a time, with the identity on every other
factor. This gives $\mathcal R_2$ as a linear
image of the stated convex hull.
\end{proof}

\subsection{Independent rotations}

There is a second way for the same obstruction to
occur even if the original group elements in the
two slots are independent.

\begin{lem}\label{lem:diagonalface}
The convex hull of
$R\otimes S$ for independent rotations $R,S\in\SO(3)$
has no finite semidefinite lift.
\end{lem}

\begin{proof}
Put $\omega=\sum_{j=1}^3 e_j\otimes e_j$.
Then
\[
 \ip{\omega}{(R\otimes S)\omega}
 =\sum_{i,j}R_{ij}S_{ij}
 =3-\tfrac12\|R-S\|_F^2 .
\]
The exposed face at value three consists exactly of
convex combinations of generators with $R=S$.
It equals $\mathcal R_2$, so the assertion follows
from Proposition~\ref{prop:rotation}.
\end{proof}

This lemma is separate from the two-doublet case
in Theorem~\ref{th:channel}. In one setting a tensor
product of representations gives an invariant
subspace on which the action is $R\otimes S$. In
the other a direct sum gives quaternion products of
total degree two. The operations on representations
affect the available moments differently.

\section{Mixed conjugations}\label{sec:conj}

We now prove Theorem~\ref{th:channel}. We allow
arbitrary multiplicities and reducible representations.
All linear extractions from complex matrices below
are real linear maps on their real and imaginary
parts. In particular an intertwining isomorphism
with the complexification of a real representation
can be followed by taking real parts in the real
basis.

\subsection{Reduction to rank-one factors}

Let $H=\rho(G)\subset\UU(V_{\C})$, a compact connected
Lie group. Write $\mathfrak h=\Lie(H)$ for its Lie
algebra, a real subspace of the skew-Hermitian matrices.
For $k=1$ the action in \eqref{eq:Kdef} preserves this
subspace and restricts to $\Ad_H$. Restriction gives a
linear image of the convex hull on the full matrix
algebra. If needed one can project to $\mathfrak h$
after restriction, making the map defined on the
whole ambient space.

For clarity we state the adjoint theorem used in this reduction.

\begin{quote}
For a compact connected Lie group with a simple Lie
algebra ideal of rank at least two, the convex hull of
the adjoint operators on its Lie algebra has no finite
semidefinite lift \cite[Theorem 1.2]{Ganz}.
\end{quote}

It follows that if $K_1(\rho)$ has a finite lift,
the semisimple part of $\mathfrak h$ is a sum of
rank-one simple ideals. This is where the application
to arbitrary compact groups depends on the cited
preprint. The orbit classification and the partial
cross moment results have no such dependence.

By the structure theorem for compact connected
groups \cite{BtD,Knapp}, there is a surjection onto
$G$ from the product of its connected center and
the simply connected compact simple groups covering
the derived group. Pulling a representation back
along a surjection does not change the set of
conjugations. The connected center acts by scalars
by hypothesis, which disappear under conjugation.
We can omit simple factors acting trivially. The
differential on any other simple factor is injective
because the kernel is an ideal. Distinct nonzero
simple images commute with one another and have
zero intersections, since an element in an
intersection would be central in a simple image.
More generally the image of one has zero intersection
with the sum of the others for the same reason.
They are exactly the simple ideals of the derived
algebra of the image.

Thus, after excluding the higher-rank case, the
active factors on the cover are copies of $\SU(2)$
and they vary independently. If no factor is active
then $H$ consists of scalars and all conjugations are
the identity. This gives a point of order one. The
argument also explains why a central character common
to all blocks is harmless, while distinct characters
would affect the cross blocks.

\subsection{Higher tensor powers}

For $k\ge j\ge1$ there is a linear map from
$K_k(\rho)$ onto $K_j(\rho)$. Apply a map on the
large matrix algebra to inputs of the form
$X\otimes I^{\otimes(k-j)}$ and take normalized partial
trace on the last $k-j$ factors of the output.
Every generating conjugation gives exactly the
$j$-fold conjugation of $X$. Consequently the
one-copy higher-rank exclusion applies for every $k$.

If a rank-one factor is active, the restrictions
of the adjoint action to the corresponding ideal
give all of $\SO(3)$. On two slots restrict
conjugation to the real tensor square of that ideal.
This subspace embeds as claimed in the full matrix
algebra. Indeed real linearly independent
skew-Hermitian matrices are complex linearly
independent. In a complex linear relation the real
coefficients combine to a skew-Hermitian matrix, while
the imaginary coefficients including the factor $i$
combine to a Hermitian one. Their sum can vanish
only when both vanish.
Taking tensor products of such independent families
proves independence in the tensor algebra.
It follows that $\mathcal R_2$ is a linear image of
$K_2(\rho)$. Proposition~\ref{prop:rotation} and
the partial trace map exclude lifts for every $k\ge2$.
This proves the higher-copy assertion of
Theorem~\ref{th:channel}.

\subsection{Excluding higher weights at one copy}

On the cover, the complex irreducibles are tensor
products of the factors
\[
 V_m=\Sym^m(\C^2),\qquad m=0,1,2,\ldots
\]
for the individual $\SU(2)$ groups \cite{BtD}. Since
the representation is unitary we may decompose it as
an orthogonal sum of irreducibles. Restricting to
operators on any one summand yields a linear image
of the full conjugation body. Within that summand
we may further restrict to a tensor factor by
putting identity operators on the remaining slots.
The normalized partial trace gives a fixed extraction
on all operators.

Suppose some $V_m$ with $m\ge2$ occurs. On
$\End(V_m)$ the representation is
\begin{equation}\label{eq:CG}
 V_m\otimes V_m^*\simeq
 V_0\oplus V_2\oplus\cdots\oplus V_{2m}.
\end{equation}
To see the formula on characters, for
$\diag(z,z^{-1})$ with $|z|=1$ use
$\chi_m(z)=\sum_{j=0}^m z^{m-2j}$. It is equal to
its conjugate. The coefficient of $z^{2i}$ in its
square is $m+1-|i|$ for $|i|\le m$, which is also
the coefficient in $\sum_{j=0}^m\chi_{2j}$.
Each element of $\SU(2)$ is conjugate to a point
of this torus, so equality of characters proves
\eqref{eq:CG}.

The representation $V_2$ is the complexification
of the real rotation action on $\mathfrak{su}(2)$.
This follows also from \eqref{eq:CG} for $m=1$,
by removing the scalar line in $\End(\C^2)$.
The representation $V_2\otimes V_2$ is the direct
sum $V_0\oplus V_2\oplus V_4$ by the same computation.
It therefore occurs as an invariant subspace in
\eqref{eq:CG} for every $m\ge2$. Choose a fixed
intertwining isomorphism to the complexified rotation
tensor square and project the output to it. In a
real basis of that tensor square the resulting
matrices are $R\otimes R$ with $R$ ranging over
$\SO(3)$. Taking real parts gives the required
linear map of real convex bodies. The image
$\mathcal R_2$ has no finite lift.

There remains the possibility that one irreducible
summand uses two different factors, each with weight
one. Restrict the matrix algebra of that summand to
traceless operators in those two slots and identities
in all the others. The action obtained is the
complexification of $R\otimes S$ with independent
rotations $R,S$. Lemma~\ref{lem:diagonalface} rules
this out. This exhausts the tensor products other
than the trivial representation and a single
standard doublet.

\subsection{The data in cross blocks}

After this reduction the representation is an
orthogonal direct sum of trivial lines and of
individual standard doublets. Repetitions of a given
constituent do not change the affine isomorphism
type of the conjugation body. To verify this, choose
intertwining bases in all copies of a constituent.
If the acting blocks are $U_i$ and $U_j$, the map on
the rectangular matrix block from $j$ to $i$ is
\[
 X\longmapsto U_i X U_j^* .
\]
It depends just on the types, and the action on
different rectangular blocks has no interactions.
Retaining one copy per type and repeating its
rectangular operators are mutually inverse linear
maps on the respective generating sets and hence
affine inverses on the convex hulls.

Suppose there are $s$ distinct doublets, with
quaternion parameters $q_1,\ldots,q_s\in S^3$.
On the rectangular block between doublets $i,j$,
the entries of the operator on a matrix unit
record every product
\[
 (U(q_i))_{\alpha\mu}\,
 \overline{(U(q_j))_{\beta\nu}} .
\]
Since the four coefficient matrices in
\eqref{eq:quaternion} form a complex basis,
applying the two inverse changes of basis recovers
the entries of $q_i q_j\trans$, also when $i=j$.
Conversely these entries recover the rectangular
operator. When a trivial constituent is present, its
cross blocks give all entries of $U(q_i)$, hence all
of $q_i$ as well. The trivial diagonal is constant.

Writing $q$ for the column of all $q_i$, we obtain
affine isomorphisms with the bodies in this table.
\begin{equation}\label{eq:blocktable}
\begin{array}{ll}
 \text{No trivial constituent}&
 \conv\{qq\trans:q_i\in S^3\},\\[2pt]
 \text{Trivial constituent present}&
 \conv\{(1,q\trans)\trans(1,q\trans):q_i\in S^3\}.
\end{array}
\end{equation}
The second line is the full quadratic moment body
of $(S^3)^s$ in matrix coordinates. In the first
line the common sign is invisible, while in the
second line changing all signs reverses the
recorded means.

\subsection{Completing the list and determining order}

With a trivial constituent and $s\ge2$, the second
line of \eqref{eq:blocktable} has no finite lift by
Theorem~\ref{th:orbit}. Without a trivial constituent
and $s\ge3$, the first line has no finite lift by
Proposition~\ref{prop:block}. For clarity, the latter
obstruction consists in fixing one quaternion up
to sign on an exposed face. All homogeneous mixed
moments with that quaternion then give first
moments of the other factors after the common
choice of sign.

For the three remaining nontrivial cases the sizes
follow directly from the matrix slices.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Parameters & Matrix order & Equations & Dimension\\
\midrule
$q_1 q_1\trans$ & 4 & 1 & 9\\
$(1,q_1\trans)\trans(1,q_1\trans)$ & 5 & 2 & 13\\
$qq\trans$ for $s=2$ & 8 & 2 & 34\\
\bottomrule
\end{tabular}
\end{center}
The descriptions in Propositions~\ref{prop:sphere}
and \ref{prop:block} prove all three upper bounds.
The dimensions exceed those of $\SSS^3,\SSS^4$ and
$\SSS^7$ respectively, so each order is minimal.
Together with the scalar case this proves
Theorem~\ref{th:channel}.

\begin{cor}\label{cor:mixlength}
For each nontrivial finite case in the table, the
least number of generating conjugations in a convex
representation of an individual point equals the
rank of the displayed moment matrix of the point.
The maximum of this least number over the body
equals the least real lift order.
\end{cor}

\begin{proof}
Use the rank-one descriptions \eqref{eq:blocktable}
and Proposition~\ref{prop:atoms}, or the trace-one
spectral decomposition for a single doublet. The
affine isomorphisms carry each generator to a
rank-one generator and every rank-one generator
comes from the representation. Full rank is attained
by a positive definite matrix in each slice.
\end{proof}

Here the number of terms is taken within the
specified group of unitaries. An unrestricted
decomposition using other unitaries could be a
different problem. The comparison between the two
kinds of size is included to identify what is
measured by the table.

\begin{example}[A center with two weights]
The circle representation $z\mapsto\diag(1,z)$ acts
trivially on diagonal matrix units and by the two
conjugate characters on the two off-diagonal units.
The convex hull is an affine copy of the disk. The
disk has the description
\[
 \begin{pmatrix}1+x&y\\y&1-x\end{pmatrix}\succeq0.
\]
Thus a nonscalar connected center can give further
finite cases. General systems of central characters
lie outside the hypothesis of Theorem~\ref{th:channel}.
For related mixtures and Schur multipliers see
Harris et al.\ \cite{Harris}.
\end{example}

\section{Finite tests and approximation}\label{sec:finite}

The local method gives an obstruction to a single
finite lift for a compact convex set. We explain how to
deduce tests involving finitely many evaluation points
and finitely many nonnegative polynomials. The points
and polynomials may depend on the prescribed order.
We also give a consequence for approximating the
moment bodies by compact sets of fixed lift order.

\subsection{A normalization for finitely many pairings}

For a nonnegative matrix $A=(A_{ij})$, a positive
semidefinite factorization of order $r$ is an expression
\[
 A_{ij}=\ip{P_i}{Q_j},\qquad
 P_i,Q_j\in\SSS^r_+.
\]
The least such order, with the convention that
one suffices for a zero matrix, is its positive
semidefinite rank \cite{FGPRT}. We use the following
normalization to keep the factors in fixed compact
sets independent of the number of indices.

Lemma~\ref{lem:norm} and its proof closely follow \cite[Lemma~11.1]{Ganz}.

\begin{lem}\label{lem:norm}
If $0\le A_{ij}\le1$ and a factorization of order
$r$ exists, one exists with
\[
 \tr P_i\le r,\qquad\tr Q_j\le1
\]
for all row and column indices.
\end{lem}

\begin{proof}
Compress to the linear span of the ranges of the
row factors, compressing the column factors by the
same orthogonal projection. The pairings are
unchanged. If the dimension $s$ of this span is
zero, take all factors zero. Otherwise their convex
hull on the row side contains a positive definite
matrix, since the average of the row factors has
zero kernel in this span.

Choose $P$ maximizing the determinant on that
compact convex hull. It is positive definite.
The derivative of $\log\det$ along the segment from
$P$ to each row factor gives
$\tr(P^{-1}P_i)\le s$. Replace the factors by
\[
 P^{-1/2}P_iP^{-1/2},\qquad P^{1/2}Q_jP^{1/2}.
\]
The row traces are now at most $s$. The new column
traces are $\ip{P}{Q_j}$, convex combinations of
entries of the original matrix, hence at most one.
The pairings are preserved. Pad by zero rows and
columns to order $r$.
\end{proof}

In particular the set of finite matrices of fixed
shape and positive semidefinite rank at most $r$ is
closed. For a convergent sequence divide by a
common positive upper bound for the entries, use
the compact trace bounds of Lemma~\ref{lem:norm}
and pass to a subsequence. Rescaling gives the
factorization of the limit.

\subsection{A finite certificate for each proposed order}

Let $K\subset\R^N$ be compact convex and nonempty
with $K=\conv Y$ for compact $Y$. Write $\mathcal F$
for the collection of affine functionals $f$ with
\[
 f\ge0\text{ on }K,\qquad
 \|\text{linear part of }f\|\le1,\qquad
 \max_K f\le1.
\]
Every affine functional nonnegative on $K$ is a
positive multiple of one in $\mathcal F$ by dividing
by the larger of one, its maximum and the norm of
its linear part. In
particular $K$ is the intersection of the half-spaces
$f\ge0$ with $f\in\mathcal F$.

Proposition~\ref{prop:finite} and its proof closely follow \cite[Proposition~11.2]{Ganz}.

\begin{prop}\label{prop:finite}
If $K$ has no finite lift, for each positive integer
$r$ there are finitely many $y_i\in Y$ and
$f_j\in\mathcal F$ for which
\[
 A=(f_j(y_i))_{ij}
\]
has positive semidefinite rank greater than $r$.
\end{prop}

\begin{proof}
Suppose all the finite matrices have factorizations
of order at most $r$. By Lemma~\ref{lem:norm}
we can use the compact set of positive semidefinite
matrices of trace at most $r$ for each $y\in Y$,
and the corresponding set of trace at most one for
each $f\in\mathcal F$. In the product of those compact
sets the equations
\[
 \ip{P_y}{Q_f}=f(y)
\]
are closed conditions with the finite intersection
property. Compactness of the product gives
simultaneous factors for every $y,f$.

Take the affine equations on a pair $(z,P)$
\[
 f(z)=\ip{P}{Q_f}\quad(f\in\mathcal F).
\]
They have the feasible pairs $(y,P_y)$, and only
finitely many of the equations are needed since the
affine functionals on the pair space have finite
dimension. Impose $P\succeq0$. The projection onto
$z$ contains $Y$, thus $K$, and is contained in
every half-space $f\ge0$ by positivity of the
pairings. This gives a finite lift of $K$, with
free $z$ variables encoded by differences of
nonnegative scalar variables if required. This is
a contradiction.
\end{proof}

This is a compactness argument closely related to
cone factorization \cite{GPT}. It only uses finite
order in the reconstruction, since the implication
needed here is nonexistence at every order. The
forward direction with an explicit size bound follows
from Lemma~\ref{lem:dual}. Given a lift of order $r$,
choose a feasible preimage $Z_i$ for each $y_i$.
The factorization
\[
 f_j(y_i)=\ip{\diag(1,Z_i)}{\diag(c_j,D_j)}
\]
has order at most $r+1$. The scalar block accounts
for a positive minimum of the functional, when
present.

For $K=M_k(X)$ take $Y=J_k(X)$. The columns then
come from actual polynomials nonnegative on $X$,
of degree at most $k$. With the list
\eqref{eq:jointintro}, the column polynomials use
only the prescribed cross terms. Thus in
Corollary~\ref{cor:three} every column in a finite
test can be chosen to involve at most the same
three measured entries beyond its marginal data.

\begin{cor}[Local point configurations]\label{cor:localpoints}
Let $X$ be a connected orbit as in
Theorem~\ref{th:orbit} in one of its negative cases.
Let $U\subset X$ be any nonempty relatively open
set. For every $r$ there are finitely many
$p_i\in U$ such that $\conv\{J_k(p_i)\}_i$ has
no lift of order at most $r$. One can witness this
with columns from polynomials nonnegative on all
of $X$.
\end{cor}

\begin{proof}
Choose a compact semialgebraic neighborhood $Y_0$
inside $U$ with nonempty relative interior in $X$,
for example the intersection with a sufficiently
small closed ball centered at a point of $U$.
Here semialgebraicity follows from the orbit
argument in Section~\ref{sec:orbits}. Suppose the
finite matrices with rows in $J_k(Y_0)$ and columns
from $\mathcal F$ for $M_k(X)$ all had positive
semidefinite rank at most $r+1$. The construction of
Proposition~\ref{prop:finite} then yields a lifted set
$L$ with
\[
 J_k(Y_0)\subset L\subset M_k(X).
\]
The affine equations use the original family
$\mathcal F$, so the second inclusion holds even
when the row set is smaller.

Apply Remark~\ref{rem:local} to this lift and
$Y_0$. For $k\ge3$, the supporting height from the
common sphere is available everywhere in the
interior patch. The argument of Theorem~\ref{th:cubics}
uses inequalities valid on $M_k(X)$ and contradicts
the lift. For $k=2$ the orbit has codimension at
least two, and Corollary~\ref{cor:two} finds an
open part of the interior patch with two independent
normal Hessians. Use Theorem~\ref{th:local2} in the
same way. This proves that some finite matrix has
positive semidefinite rank greater than $r+1$.
Its columns are nonnegative on the convex hull of
its rows, so the forward bound just proved excludes
a lift of order at most $r$ for that finite hull.
\end{proof}

\subsection{Positive distance at fixed order}

Corollary~\ref{cor:distance} and its proof closely follow \cite[Corollary~11.5]{Ganz}.

\begin{cor}\label{cor:distance}
For a compact convex set $K$ without a finite
semidefinite lift and for each fixed $r$, there is a
number $\delta_r(K)>0$ such that
\[
 d_H(K,L)\ge\delta_r(K)
\]
for every nonempty compact convex $L$ in the same
Euclidean space with a lift of order at most $r$.
Here $d_H$ denotes Hausdorff distance.
\end{cor}

\begin{proof}
Choose the finite test in Proposition~\ref{prop:finite}
with rank greater than $r+1$. By closedness, its
distance in maximum entry norm from the set of
matrices of positive semidefinite rank at most
$r+1$ is some $\rho>0$. Let $h=d_H(K,L)$ and
choose $z_i\in L$ within $h$ of $y_i$. Since each
$f_j$ is $1$-Lipschitz, $f_j+h$ is nonnegative
on $L$. The matrix with entries $f_j(z_i)+h$ has
a factorization of order at most $r+1$ and differs
entrywise from the test by at most $2h$. Hence
$h\ge\rho/2$.
\end{proof}

For the partial moment bodies this rules out
approximation with bounded total order even if the
approximating sets may move to either side of the
target. The argument gives no rate of divergence.
Quantitative lower bounds in terms of other measures
of complexity are studied, for example, by Fawzi
and Safey El Din \cite{FSE}.

\section{Scope and further questions}\label{sec:end}

The local obstruction at order two used two
independent quadratic parts of affine heights.
A general analytic hypersurface has only one
normal direction. The positive classification for
compact orbits at that codimension came from the
existence of an invariant sphere and equality of
dimensions. It would be useful to determine which
nonhomogeneous compact analytic hypersurfaces have
liftable quadratic moment bodies. Higher jets of
their single height can carry information invisible
to the pencil considered here.

A second question concerns products of two circles.
Our proof at three tangent directions relies on a
nonnegative quartic outside the sum-of-squares cone.
That obstruction disappears for a quartic in two
variables. In higher dimensions the sufficient
patterns of cross entries in Corollary~\ref{cor:three}
raise a different question. How few scalar cross
measurements can already prevent a lift, when all
the marginal quadratic data remain available?
The criterion \eqref{eq:arrow} asks for both
off-center parts on a relatively open set. Knowing
it at a single pair of poles does not ensure that
the functions from a putative lift are smooth there.

Finally the connected center in
Theorem~\ref{th:channel} was required to act through
a common character. Different characters couple the
cross blocks to extra phase variables. The description
of the doublet cases indicates why forgetting or
retaining their linear coordinates can be decisive.
A classification with varying central characters
would have to account for the relations among these
phases as well as the semisimple constituents.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{Av} Gennadiy Averkov.
Optimal size of linear matrix inequalities in semidefinite approaches to polynomial optimization.
\arx{1806.08656} (2018).

\bibitem{AS} Gennadiy Averkov and Claus Scheiderer.
Convex hulls of monomial curves, and a sparse positivstellensatz.
\arx{2303.03826} (2023).

\bibitem{Bar} Alexander Barvinok. \emph{A Course in Convexity}. Graduate Studies in Mathematics 54, American Mathematical Society, 2002. \doi{10.1090/gsm/054}.

\bibitem{BKM} Renato G. Bettiol, Mario Kummer, and Ricardo A. E. Mendes.
Convex Algebraic Geometry of Curvature Operators.
\arx{1908.03713} (2019).

\bibitem{BGH} Leonardo Biliotti, Alessandro Ghigi, and Peter Heinzner.
Polar orbitopes.
\arx{1206.5717} (2012).

\bibitem{BSV} Grigoriy Blekherman, Gregory G. Smith, and Mauricio Velasco.
Sums of squares and varieties of minimal degree.
\arx{1308.0751} (2013).

\bibitem{BCR} Jacek Bochnak, Michel Coste, and Marie-Fran\c{c}oise Roy. \emph{Real Algebraic Geometry}. Springer, 1998. \doi{10.1007/978-3-662-03718-8}.

\bibitem{BV} Stephen Boyd and Lieven Vandenberghe. \emph{Convex Optimization}. Cambridge University Press, 2004. \doi{10.1017/CBO9780511804441}.

\bibitem{BtD} Theodor Br\"ocker and Tammo tom Dieck. \emph{Representations of Compact Lie Groups}. Graduate Texts in Mathematics 98, Springer, 1985. \doi{10.1007/978-3-662-12918-0}.

\bibitem{CL} Man-Duen Choi and Tsit-Yuen Lam. Extremal positive semidefinite forms. \emph{Math. Ann.} \textbf{231} (1977), 1--18. \doi{10.1007/BF01360024}.

\bibitem{Faw} Hamza Fawzi.
The set of separable states has no finite semidefinite representation except in dimension $3\times 2$.
\arx{1905.02575} (2019).

\bibitem{FGPRT} Hamza Fawzi, João Gouveia, Pablo A. Parrilo, Richard Z. Robinson, and Rekha R. Thomas.
Positive semidefinite rank.
\arx{1407.4095} (2014).

\bibitem{Survey} Hamza Fawzi, João Gouveia, Pablo A. Parrilo, James Saunderson, and Rekha R. Thomas.
Lifting for Simplicity: Concise Descriptions of Convex Sets.
\arx{2002.09788} (2020).

\bibitem{FSE} Hamza Fawzi and Mohab Safey El Din.
A lower bound on the positive semidefinite rank of convex bodies.
\arx{1705.06996} (2017).

\bibitem{FSP} Hamza Fawzi, James Saunderson, and Pablo A. Parrilo.
Equivariant semidefinite lifts and sum-of-squares hierarchies.
\arx{1312.6662} (2013).

\bibitem{Ganz} David Ganz (contributor). Semidefinite lifts of mixed-unitary channels and adjoint representations. \href{https://hexagonmath.org/2701.01026v1}{Hexagon 2701.01026v1} (2027).

\bibitem{Girard} Mark Girard, Debbie Leung, Jeremy Levick, Chi-Kwong Li, Vern Paulsen, Yiu Tung Poon, and John Watrous.
On the mixed-unitary rank of quantum channels.
\arx{2003.14405} (2020).

\bibitem{GPT} João Gouveia, Pablo A. Parrilo, and Rekha Thomas.
Lifts of convex sets and cone factorizations.
\arx{1111.3164} (2011).

\bibitem{Harris} Samuel J. Harris, Rupert H. Levene, Vern I. Paulsen, Sarah Plosker, and Mizanur Rahaman.
Schur multipliers and mixed unitary maps.
\arx{1807.06491} (2018).

\bibitem{Hilbert} David Hilbert. \"Uber die Darstellung definiter Formen als Summe von Formenquadraten. \emph{Math. Ann.} \textbf{32} (1888), 342--350.

\bibitem{Knapp} Anthony W. Knapp. \emph{Lie Groups Beyond an Introduction}. Birkh\"auser, 1996. \doi{10.1007/978-1-4757-2453-0}.

\bibitem{KS} Tim Kobert and Claus Scheiderer.
Spectrahedral representation of polar orbitopes.
\arx{2010.02045} (2020).

\bibitem{LW} Colin Do-Yan Lee and John Watrous.
Detecting mixed-unitary quantum channels is NP-hard.
\arx{1902.03164} (2019).

\bibitem{SSS} Raman Sanyal, Frank Sottile, and Bernd Sturmfels.
Orbitopes.
\arx{0911.5436} (2009).

\bibitem{Sau} James Saunderson.
Limitations on the expressive power of convex cones without long chains of faces.
\arx{1902.06401} (2019).

\bibitem{SPW} James Saunderson, Pablo A. Parrilo, and Alan S. Willsky.
Semidefinite descriptions of the convex hull of rotation matrices.
\arx{1403.4914} (2014).

\bibitem{Curve} Claus Scheiderer. Semidefinite representation for convex hulls of real algebraic curves. \arx{1208.3865} (2012).

\bibitem{Sch} Claus Scheiderer.
Spectrahedral shadows.
\arx{1612.07048} (2016).

\bibitem{Curves} Claus Scheiderer. Convex hulls of curves in $n$-space. \arx{2410.02359} (2024).

\end{thebibliography}
\end{document}